\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage[paper=a4paper,top=27mm,bottom=27mm,left=29mm,right=29mm,headheight=14pt,headsep=13pt]{geometry}
\usepackage{xcolor}
\usepackage[unicode,bookmarksopen=false]{hyperref}
\definecolor{link}{HTML}{154E61}
\hypersetup{colorlinks=true,urlcolor=link,linkcolor=link,citecolor=link,pdfauthor={Zhennuo Xiang},pdftitle={An infinite-dimensional real Banach space on which every operator attains its norm},pdfsubject={Norm attainment for operators on Banach spaces}}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1}}
\newcommand{\textkeypoint}[1]{\emph{#1}}
\newcommand{\major}[1]{\par\medskip\noindent\textbf{#1}}
\title[Norm attainment for all operators]{An infinite-dimensional real Banach space on which every operator attains its norm}
\author{Zhennuo Xiang}
\address{Central University of Finance and Economics}
\email{zhennuoxiang@gmail.com}
\date{}
\makeatletter
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}%
  {1.5ex plus .5ex minus .2ex}{.55ex}{\normalfont\bfseries}}
\makeatother
\begin{document}
\begin{abstract}
We construct an infinite-dimensional closed subspace $X$ of a reflexive real Banach space and a dense $G_\delta$ set of equivalent norms on $X$ for each of which every bounded linear operator on $X$ attains its norm. Lin, Lei and Sheng previously formalized the existence of spaces with universal norm attainment over both the real and the complex fields. In our construction every operator on $X$ has the form $aI+K$ with $K$ compact. Tensor products of Walsh matrices give finite traces converging to the functional $aI+K\mapsto a$ in the norm of $L(X)^*$. We combine this approximation with fourth-power estimates on $X$ and its dual to control all compact perturbations in a single renorming argument.
\end{abstract}
\maketitle

\allowdisplaybreaks[1]
\interfootnotelinepenalty=10000
\clubpenalty=9500
\widowpenalty=9500
\displaywidowpenalty=9500
\raggedbottom
\setlength{\emergencystretch}{2em}
\setlength{\abovedisplayskip}{5.5pt plus 2pt minus 1pt}
\setlength{\belowdisplayskip}{5.5pt plus 2pt minus 1pt}
\setlength{\abovedisplayshortskip}{3pt plus 2pt minus 1pt}
\setlength{\belowdisplayshortskip}{4pt plus 2pt minus 1pt}
\section{Introduction}

For a nonzero Banach space $X$, write $L(X)$ for the space of bounded linear operators on $X$ and $\mathcal K(X)$ for its ideal of compact operators. An operator $T$ attains its norm if $\|Tx\|=\|T\|$ for some unit vector $x$. In their study of extremal problems for linear operator pencils, Khatskevich, Ostrovskii and Shulman asked whether every operator on an infinite-dimensional Banach space could have this property \cite[Problem~8]{KOS}. Ostrovskii recorded the restrictions on such a space in a 2005 collection of problems \cite[Problem~12.1]{O1} and later posed the question on MathOverflow \cite{O3}. The question also appears in the collection of Guirao, Montesinos and Zizler \cite[Problem~217]{GMZ}.

Lin, Lei and Sheng \cite{LLS} proved the existence assertion over both the real and the complex fields. Their Lean formalization was registered in Palomar on 15 December 2026 (UTC), before \href{https://hexagonmath.org/2612.03189v1}{the first version of this paper} appeared on 17 December. We learned of their work after posting that version. Here we give a real construction and isolate a sufficient condition for norm attainment on a dense $G_\delta$ set of equivalent norms. We compare the two constructions in Subsection~\ref{sec:lls}, after the proof of Theorem~1.

\major{Theorem~1.} There is an infinite-dimensional real Banach space $(X,N)$ such that for every $T\in L(X)$ there is an $x$ with $N(x)=1$ and $N(Tx)=\|T\|_N$.

\subsection{Restrictions on the space and on its norm}

If all operators attain their norms, rank-one operators show that every functional does so. By James's theorem \cite{J}, $X$ is reflexive. Hence $L(X)$ is the dual of the projective tensor product $X\widehat\otimes_\pi X^*$. Each $T$ attains its norm on a unit elementary tensor obtained from a norming vector for $T$ and a supporting functional at its image. A second application of James's theorem gives reflexivity of the tensor product and of $L(X)$. Kalton \cite[Theorem~2]{K} thus rules out nonseparable spaces. Holub \cite{H} rules out infinite-dimensional examples with the approximation property. Using James boundaries, Dantas, Jung and Mart\'{i}nez-Cervantes \cite[Theorems A and 3.8]{DJC} found an obstruction in terms of weak operator closures and norm-closed convex hulls. In particular, they excluded the bounded compact approximation property. Separability here is part of the background. The space below is built directly from countably many finite-dimensional blocks.

Baker \cite[Theorem~1 and Corollary 2]{B} claimed a reflexivity criterion for operator spaces without the approximation hypothesis. The criterion would imply that in a reflexive operator space every operator is a norm limit of finite-rank operators. In a 2018 comment on \cite{O3}, Ostrovskii pointed out a difficulty in the last paragraph of the proof. If $A$ is a closed subspace of a reflexive operator space $L$, the canonical identification sends $A^{\perp\perp}$ to $A$, whereas $(A^\perp)^*$ identifies with $L/A$. Thus, if the vertical bar on p. 367 of \cite{B} denotes a quotient, the bipolar on the right cannot be substituted for the quotient on the left. Subsection~\ref{sec:conclusion} gives an example with the same domain and range for which $L(X)$ is reflexive and $I$ is noncompact.

The choice of norm matters even after the underlying space has been found. Ostrovskii \cite[Theorem~2]{O2} proved that every infinite-dimensional space admits an equivalent norm for which some projection onto a hyperplane fails to attain its norm. Dantas, Jung and Mart\'{i}n \cite[Theorem~5.1]{DJM} obtained a projection whose second adjoint fails to attain its norm. On a reflexive space an operator attains its norm if and only if its adjoint does. We exploit this symmetry by treating the unit vector and the unit functional as two variables and modifying both polar balls at once. We prove that the good norms on one particular space form a residual set. Other equivalent norms on that space still admit the preceding counterexamples.

\subsection{Two sources of the construction}

We need a space on which the noncompact part of every operator is determined by one scalar. Argyros and Haydon \cite{AH} solved the scalar-plus-compact problem. Their space has dual isomorphic to $\ell_1$ and hence is nonreflexive. In a recent preprint Wang and Zhu \cite[Theorem~1.2]{WZ} constructed a reflexive real space in which every operator from a closed subspace to the ambient space is a compact perturbation of a scalar multiple of the inclusion. Their ambient space has a basis, so Holub's obstruction applies to it. To make room in a subspace for the Walsh matrices used below, we replace one-dimensional coordinates by finite-dimensional blocks of unbounded dimension.

The next problem is to recover that scalar from the values of an operator on vectors. For this we turn to constructions of spaces without the approximation property. Enflo \cite[Lemma 3]{E} estimated differences of normalized traces on consecutive levels and summed them to obstruct finite-rank approximation. Figiel and Pe{\l}czy\'{n}ski \cite[proof of Proposition~1, (5)--(6)]{FP} decomposed these differences into finite sums of elementary tensors with summable norm bounds. In the version of Davie's construction \cite{D} given by Casazza, Garc\'{i}a and Johnson \cite[(2.4)]{CGJ}, the summands are explicitly indexed by rows. A recent preprint of Guo, Sun and Sun \cite[Propositions 2.8 and 3.5]{GSS} also gives a consecutive-level difference identity and uses traces of compressions to separate the identity from compact operators. Here the traces have a second purpose. Their limit must recover the scalar part of every operator, since the renorming argument will test that limit on the entire operator unit ball.

At each level we use tensor products of two Walsh matrices of order four to define ten indexed orthonormal bases, allowing repetitions at the first few levels. We alternate between two sets of five on successive levels. Inner products between rows from differently labelled bases decay geometrically with the level. This controls both off-diagonal terms within one level and mixed terms between levels. The limiting functional takes the value one at the identity and vanishes on all compact operators. The scalar-plus-compact property identifies it with
\[
\chi(aI+K)=a .
\]
Each finite trace is a linear combination of point evaluations. Summability of the successive differences therefore gives convergence to $\chi$ in the norm of $L(X)^*$.

To retain the scalar-plus-compact decomposition after introducing the blocks, we modify the recursive norm of Wang and Zhu \cite{WZ} by allowing successive intervals to carry independent chains. We take an $\ell_{4/3}$ norm along each chain and an $\ell_4$ norm across intervals. The first exponent gives growth faster than the square root along a prescribed chain. The second yields a lower fourth-power estimate on successive blocks. Transferring the estimates to the subspace and its dual gives the hypotheses of our renorming theorem.

\subsection{Why the renorming uses two scales}

Let $K$ be compact. If $z_i\rightharpoonup x$ and $g_i\rightharpoonup f$, then $g_i(Kz_i)\to f(Kx)$. Even for sequences in the two unit balls, the limit of $g_i(z_i)$ can differ from $f(x)$. The standard orthonormal basis $(e_i)$ of $\ell_2$ and the associated functionals give a difference of one. As observed by Ostrovskii and Petrov in the comments on \cite{O3}, the compact diagonal operator $Ke_i=-e_i/(i+1)$ gives an operator $I+K$ of norm one that takes no unit vector to a unit vector. A scalar-plus-compact representation by itself cannot eliminate the discrepancy.

We retain the scalar limit as a third coordinate. If the discrepancy is $d$, the operator evaluations along a maximizing sequence of pairs tend to $f(Tx)+d\chi(T)$. Choosing witnesses separately for each operator would make them depend on the compact perturbation. Formula \eqref{eq:2} and Mazur's lemma yield a finite convex average valid uniformly on the whole operator unit ball. To realize the average on a single pair of polar balls, we first divide the limit pairs into coarse cells with a finite family of samples common to each cell. For each sample at each fine centre we then add a small multiple of a biorthogonal pair. For a fixed old sample in a cell, matching the correction indices recovers the prescribed evaluation at the identity. Different correction indices for that sample give a strictly smaller pairing. This distinction prevents a maximizing sequence from moving indefinitely among the new generators.

Why are two scales needed? A norm-compact set of limit pairs would require only finitely many witnesses at a given accuracy. In general we have only a countable net. The added points could themselves form a maximizing sequence with a nonzero discrepancy. We therefore assign weights that decrease with the fourth powers of the norms of the centres. A drop in norm at a weak limit earns a larger weight there. Coarse cells ensure that centres leaving every finite collection of cells stay a definite norm distance from their limit. A fine net and exact matching of the scalar coordinate make the approximation error smaller than the resulting gain in weight. This is the reason for requiring fourth-power estimates on both sides in Proposition~A.

One issue of convexity remains. Points of a ball can be approximated by convex combinations of generators, but choosing a generator with the largest evaluation may destroy the discrepancy. In Subsection~\ref{sec:sampling} we sample independently from the two convex combinations and take a limit of the laws including the third coordinate. Independence lets us compute the mean discrepancy from the two barycentres. In this way a single sequence of pairs of generators retains both required estimates.

\subsection{Two propositions}

\major{Proposition~A (Renorming).} Let $X$ be an infinite-dimensional separable reflexive real Banach space with the following properties.

\begin{enumerate}
\item $L(X)$ is reflexive and $L(X)=\mathbb RI+\mathcal K(X)$.
\item There is an equivalent norm $p$ such that both $p$ and $p^*$ satisfy the following condition. With $P$ denoting either norm, if $y_i\rightharpoonup y$, then
\begin{equation}
\liminf_i P(y_i)^4\ \ge\ P(y)^4+c\liminf_i P(y_i-y)^4
\label{eq:1}\end{equation}
for a fixed $c>0$.

\end{enumerate}
Then, in the logarithmic uniform metric on the equivalent norms, there is a dense $G_\delta$ set of norms each of which makes all operators norm attaining.

\major{Proposition~B (The underlying space).} There is a real space satisfying the hypotheses of Proposition~A with $c=1$ in \eqref{eq:1}.

To prove Theorem~1, apply Proposition~A to the space of Proposition~B and choose one norm from the resulting dense $G_\delta$ set. We prove Proposition~A in Section~\ref{part:renorm}. For Proposition~B, Section~\ref{part:norm} defines the recursive norm. In Section~\ref{part:decomp} we select blocks twice. The first selection produces finite averages with prescribed coefficient estimates. The second keeps those estimates while making the remaining errors small on disjoint intervals. Using the same coefficients for the original blocks and their images then forces the scalar-plus-compact decomposition. Section~\ref{part:space} constructs the subspace and verifies the remaining hypotheses of Proposition~A.

Throughout, $p$ is the auxiliary norm, $D$ an arbitrary initial norm, $G$ the result of one perturbation and $N$ the final norm. We use $B_D$ for the closed unit ball of $D$, $D^*$ for the dual norm and $\|T\|_D$ for the corresponding operator norm.

\section{Renorming and norm attainment}\label{part:renorm}

\subsection{The scalar coordinate of a weak limit}\label{sec:limit}

Write $\chi(aI+K)=a$. Since $X^*$ is separable, we obtain a weakly null sequence of unit vectors by annihilating the first $n$ terms of a dense sequence of functionals at step $n$. Compact operators send this sequence to zero in norm, so $|a|\le\|aI+K\|$ for every equivalent norm. Put
\[
[z,g](T)=g(Tz),\qquad [z,g]\in L(X)^* .
\]
If $z_i\rightharpoonup x,\ g_i\rightharpoonup f,\ g_i(z_i)\to f(x)+d$, then
\begin{equation}
[z_i,g_i]\rightharpoonup [x,f]+d\chi\quad\text{in }L(X)^* .
\label{eq:2}\end{equation}
Indeed, for $T=aI+K$, compactness gives $Kz_i\to Kx$, proving convergence at $T$. Reflexivity of $L(X)$ makes this weak convergence. We can therefore approximate the right-hand side in the dual norm by a finite convex combination from any tail. The same convex combination can be required to approximate the weak limits of the vectors and of the functionals in their respective norms. This is Mazur's lemma in a product space. It requires no extension of partial sum projections to $X$.

On the set $\mathscr D$ of all equivalent norms on $X$ put
\[
d_{\mathscr D}(D,G)=\sup_{p(z)=1}|\log D(z)-\log G(z)|.
\]
This metric is complete. Exponentiate the uniform limit of the logarithms on the sphere and extend by positive homogeneity. The triangle inequality and two-sided bounds relative to $p$ pass to the limit. Choose compact injections $J:X\to\ell_2,\ J':X^*\to\ell_2$ using point-separating sequences of unit functionals with weights $2^{-j}$. By separability and reflexivity, closed balls in both spaces are weakly compact and metrizable. On bounded sets these injections identify the weak topology with the norm topology of their images.

We shall require the following property for both $N$ and $N^*$, with the respective norms in the formula.
\begin{equation}
\|v_i\|,\|w_i\|\le1+o(1),\quad \|(v_i+w_i)/2\|\to1
       \quad\Longrightarrow\quad v_i-w_i\rightharpoonup0 .
\label{eq:3}\end{equation}
The property is generic, in the sense that it holds on a countable intersection of dense open sets. For each positive integer $m$, approximate $D$ by $(D^2+\alpha\|J\cdot\|_2^2)^{1/2}$. The parallelogram identity gives a uniform positive midpoint deficit for pairs in the new unit ball with $\|J(v-w)\|_2\ge 1/(2m)$. Throughout a sufficiently small neighbourhood of the new norm the deficit remains uniformly positive at threshold $1/m$, as one sees by dividing both vectors by a common factor close to one. Take the union of these neighbourhoods for each $m$ and then intersect over $m$ to get \eqref{eq:3}. By reflexivity the map $D\mapsto D^*$ is an onto isometry between the spaces of equivalent norms on $X$ and on its dual. Thus we can impose \eqref{eq:3} on the dual side as well.

\subsection{Two covers and finite samples}\label{sec:cover}

Use the countable base of open balls in $\ell_2$ with finitely supported rational centres and positive rational radii. Fix two pairs of sets $C\subset C^+$ and $H\subset H^+$. Each pair consists of the inverse images under $J$ or $J'$ of two concentric open balls from this base, with strictly increasing radii. Require the inverse image of each larger closed ball to be disjoint from its negative. Fix rationals $0<\eta,\delta<1$. The inverse images of the open balls are relatively weakly open on bounded balls, which is all we need. There are only countably many choices of these parameters.

In Subsection~\ref{sec:localization} we shall place $C,H$ around the two nonzero weak limits of a maximizing sequence. Moving points outwards on one side while retaining old points on the other requires a margin in their pairings throughout the enlarged neighbourhoods. Subsection~\ref{sec:localization} deduces this margin from \eqref{eq:3} for a hypothetical non-norm-attaining operator. For now we include it in the definition of the old sets. For an arbitrary initial norm $D$ put
\[
\begin{aligned}
 A&=\{z\in B_D\cap C:\ |g(z)|\le 1-\eta\ \ (\forall g\in B_{D^*}\cap H^+)\},\\
 B&=\{g\in B_{D^*}\cap H:\ |g(z)|\le 1-\eta\ \ (\forall z\in B_D\cap C^+)\}.
\end{aligned}
\]
Let $\mathcal P$ be the closure of $\{(z,g,g(z)):z\in A,g\in B\}$ in the product of the two weak topologies and the usual topology on the scalar coordinate. We use the notation
\[
(x,f,f(x)+d)\quad\text{is denoted by}\quad \langle x,f,d\rangle .
\]
In taking the closure it is the third evaluation that passes to the limit. The quantity $d$ need not be continuous. Let $\mathcal P_0$ consist of the points of $\mathcal P$ with $d\ge\delta$.

For $0<s<1$ put
\[
t=s^2,\qquad h=s^6,\qquad \varepsilon=s^{50}.
\]
Thus $t=o(s)$, $h=o(t^2)$ and $\varepsilon=o(sh^4)$. Let $M=2+\exp(d_{\mathscr D}(D,p))$. Set
\begin{equation}
L(x)=1+s(2-p(x)^4/M^4),\qquad L_*(f)=1+s(2-p^*(f)^4/M^4).
\label{eq:4}\end{equation}
Both weights lie between $1+s$ and $1+2s$ on the respective old balls. We use $p$ and its associated dual and operator norms for the $O(\cdot)$ estimates. Constants may depend on the fixed neighbourhoods, on $\eta,\delta$ and on an upper bound for $M$. They are uniform as $D$ approaches a fixed equivalent norm. Estimates for a fixed operator $T$ may also depend on $T$.

On $\mathcal P_0$ consider the stronger metric
\[
p(x-x')+p^*(f-f')+|d-d'| .
\]
This space is separable but need not be compact. Choose a countable dense sequence of coarse centres and assign each point to the \textkeypoint{first} centre at distance less than $h$. In each nonempty cell choose a countable $\varepsilon$-net of points in the cell, called fine centres. If the cell indices tend to infinity, the distances of the selected fine centres from any fixed point of $\mathcal P_0$ are eventually at least $h/2$. Indeed, fix a coarse centre within $h/2$ of the point. If $\mathcal P_0$ is empty, the sets of new generators below are empty.

For the $m$th coarse centre $\langle x_0,f_0,d_0\rangle$, take old pairs $(Z_j,F_j)\in A\times B$ whose triples converge to it. Put $U_j=Z_j-x_0,\ V_j=F_j-f_0$. Both sequences are weakly null, and $V_j(U_j)\to d_0$. Pass to a subsequence so that the quantities
\[
|V_j(U_j)-d_0|,\quad |f_0(U_j)|,\quad |V_j(x_0)|,\quad
             |V_i(U_j)|\ (i\ne j)
\]
are all less than $\varepsilon$. For the last condition choose terms successively, controlling both orders. We also require the absolute evaluations of each tail vector and tail functional against the first $m$ terms of fixed dense sequences of dual tests to be less than $1/m$. Impose the same bound on the cross pairings with the \textkeypoint{finitely many retained tails} from all earlier cells. Thus arbitrary choices of old tails from cells with indices tending to infinity are weakly null.

By \eqref{eq:2} and Mazur's lemma retain finitely many samples with probability weights $a_j$ such that
\begin{equation}
p\Big(\sum_j a_jU_j\Big),\quad p^*\Big(\sum_j a_jV_j\Big),\quad
 \Big\|\sum_j a_j[U_j,V_j]-d_0\chi\Big\|_{L(X,p)^*}
                                  <\varepsilon .
\label{eq:5}\end{equation}
Make this choice only once per coarse cell. All its fine centres use the same old samples.

\subsection{Biorthogonal corrections and a uniform bound}\label{sec:correction}

Fix a coarse cell and a fine centre $\langle x,f,d\rangle$ in it. For each retained $j$ put
\begin{equation}
b=\sqrt{(d-t^2)/d_0},\quad z_j=x+bU_j,\quad g_j=f+bV_j,\quad
 q_j=f(x)+d-g_j(z_j).
\label{eq:6}\end{equation}
Since $d,d_0\ge\delta$, the bounds on the distance within the cell and the cross terms in Subsection~\ref{sec:cover} give $b=1+O(t^2+h)$ and
\[
q_j=t^2+O(h+\varepsilon),\qquad t^2/2<q_j<2t^2
\]
for all sufficiently small $s$. More precisely, if $t^2<\delta/2$, then $|b-1|\le2t^2/\delta$. On expanding \eqref{eq:6}, the mixed terms $f(U_j),V_j(x)$ have absolute value at most $\varepsilon+2Mh$. Hence $|q_j-t^2|\le8\varepsilon+8Mh$ when $b\le2$.

Why reserve the term $t^2$? Simply translating old samples to a new fine centre would control the error in an individual pairing only to order $h$. At the end of Subsection~\ref{sec:pairs} the available gain in weight is of order $sh^4$. Reserving $t^2$ makes $q_j$ positive at every sample. The same correction then removes the error and strictly decreases the value of a mismatched pairing relative to a matched one.

Within the cell assign an infinite set of distinct indices $k$ to each combination of a fine centre and a sample $j$, the sets being pairwise disjoint. Choose a biorthogonal family
\[
p(e_k)=1,\quad p^*(e_k^*)\le4,\qquad e_i^*(e_k)=\mathbf1_{i=k}.
\]
Require $e_k$ to be annihilated by all retained old tail functionals in the cell and $e_k^*$ to annihilate all retained old tail vectors there. Also impose the corresponding zero pairings with the coarse centre and with the fine centre assigned to this index. On both sides impose zero evaluations against the first $m+k$ terms of the fixed dense sequences of tests. Proceed inductively. Let $E$ be the finite-dimensional span of the vectors to be annihilated at this step and the preceding $e_i$. Choose finitely many unit functionals that norm $E$ up to a factor of two. Take $e_k$ to be a unit vector in the common kernel of these functionals, the prescribed functionals and the preceding $e_i^*$. For $y\in E$ we have $p(e_k-y)\ge\max(1-p(y),p(y)/2)\ge1/3$. Hahn--Banach yields $e_k^*$ as required. Both sequences are weakly null as $k\to\infty$ in a fixed cell or as the cell index $m\to\infty$.

The unweighted new points are
\[
Z'_{jk}=z_j+t e_k,\qquad
                  F'_{jk}=g_j+(q_j/t)e_k^* .
\]
The two identities below serve different purposes.
\begin{equation}
\begin{aligned}
       F'_{jk}(Z'_{jk})&=f(x)+d,\\
       [Z'_{jk},F'_{jk}]&\rightharpoonup [z_j,g_j]+q_j\chi
          \quad(k\to\infty,\text{ along the assigned indices}).
 \end{aligned}
\label{eq:7}\end{equation}
The first is exact and the second follows from \eqref{eq:2}. Apply Mazur's lemma to the second one. For each $j$ at each fine centre retain finitely many indices with probability weights so that the error of the average in the dual norm is less than $\varepsilon$. Expanding by \eqref{eq:5} and \eqref{eq:6} gives
\[
\sum_j a_j[z_j,g_j]=[x,f]+(d-t^2)\chi+O(\varepsilon),\qquad
                    \sum_j a_j q_j=t^2+O(\varepsilon).
\]
The second estimate is the first tested at $I$. Thus a two-stage finite average of matched pairs approximates $[x,f]+d\chi$ to order $\varepsilon$. There is no error of order $h$ or $t$. Indeed, for $Q\ge M$ and $b\le2$, expansion of \eqref{eq:5} bounds the error of the first average by $(4Q+4)\varepsilon$. Testing at $I$ does not increase this bound. Including the second Mazur approximation, the total error is at most $(8Q+9)\varepsilon$.

Put all retained $L(x)Z'_{jk}$ in $R$ and the corresponding $L_*(f)F'_{jk}$ in $S$. With $S^\circ$ denoting the absolute polar, define
\[
B_G=\overline{\operatorname{aconv}}(B_D\cup R)\cap S^\circ .
\]
Each new point is within $O(t)$ of its old sample before weighting and within $O(s)$ afterwards. All pairings between opposite old samples have absolute value at most $1-\eta$. Consequently every pairing between $R$ and $S$ has absolute value less than one. The definition, the bipolar theorem and the original margins give
\begin{equation}
\begin{gathered}
 R\subset B_G,\quad S\subset B_{G^*},\qquad
 B_D\cap C^+\subset B_G,\quad B_{D^*}\cap H^+\subset B_{G^*},\\
 B_G\subset\overline{\operatorname{aconv}}(B_D\cup R),\qquad
 B_{G^*}\subset\overline{\operatorname{aconv}}(B_{D^*}\cup S).
 \end{gathered}
\label{eq:8}\end{equation}
For the last inclusion one may simply take polars in $B_D\cap S^\circ\subset B_G$. Reflexivity of $X$ allows norm-closed absolutely convex hulls on the dual side. In particular $B_G$ is the unit ball of an equivalent norm and $d_{\mathscr D}(G,D)=O(s)$.

Evaluate the two-stage averages at $T=aI+K$ and multiply by the two weights in \eqref{eq:4}. The accuracy of the fine net, bilinear continuity and $|a|\le\|T\|_p$ give, simultaneously for all $\langle x,f,d\rangle\in\mathcal P_0$,
\begin{equation}
L(x)L_*(f)\big(f(Tx)+a d\big)
             \ \le\ \|T\|_G+O(\varepsilon)\|T\|_p .
\label{eq:9}\end{equation}
Here are uniform constants. Let $B_0=2M+30$ and require
\[
t<\min\{\delta/(4M),1/[16(M+1)]\},\qquad (2M+1)B_0s<\eta .
\]
The preceding bounds on $q_j$ follow from $h=t^3,\ \varepsilon=t^{25}$. On either side the distance to the old sample is at most $h+4Mt^2/\delta+8t\le10t$ before weighting and at most $B_0s$ afterwards. The increase in the absolute value of a pairing is at most $2MB_0s+B_0^2s^2<\eta$, and $d_{\mathscr D}(D,G)\le\log(1+MB_0s)$. Taking $Q=M$ gives an error coefficient of at most $9(8M+9)$ in \eqref{eq:9} at fine centres. On passing to other points, evaluations on the operator unit ball change by at most $(M+1)\varepsilon$, the product of the weights changes by at most $12\varepsilon/M$, and the original absolute evaluation is at most $M^2+2$. Thus the error in \eqref{eq:9} can be taken to be $200(M+1)\varepsilon\|T\|_p$. These bounds are independent of the number of terms in the finite convex combinations.

Fix $C,H,C^+,H^+,\eta,\delta$ and a positive integer $n$. Over all the preceding constructions with $s<1/n$ and $d_{\mathscr D}(D,G)<1/n$, take the union of the open balls of radius $\varepsilon$ centred at $G$. This union is open and dense since $D$ is arbitrary and $s$ can be arbitrarily small. Use only values of $s$ for which the estimates hold, with uniform constants whenever the equivalence constants of $D$ and $p$ are bounded. Intersect over the countable choices of parameters and of $n$ and impose \eqref{eq:3} on both sides. Baire's theorem gives a dense $G_\delta$ set. Fix a norm $N$ in this set. For each fixed choice of neighbourhoods and rational parameters there is a sequence of steps indexed by $\ell$, usually suppressed below, with
\begin{equation}
s\to0,\qquad D\to N,\qquad d_{\mathscr D}(G,N)<\varepsilon .
\label{eq:10}\end{equation}
\subsection{Pairs of generators cannot retain a positive discrepancy}\label{sec:pairs}

Fix $T=aI+K$ with $a>0$, $K$ compact and $\|T\|_N=1$. Fix one choice of parameters and consider the following requirement along steps as in \eqref{eq:10}. At each step there are sequences with
\begin{equation}
\begin{gathered}
 u_i\in A\cup R,\quad v_i\in B\cup S,\quad
 u_i\rightharpoonup u,\quad v_i\rightharpoonup v,\\
 \liminf_i v_i(Tu_i)\ge1-C_1\varepsilon,\qquad
                  \lim_i v_i(u_i)-v(u)\ge3\delta .
 \end{gathered}
\label{eq:11}\end{equation}
where $C_1$ is independent of the step.

\lead{Claim.} Condition \eqref{eq:11} cannot hold along a sequence of steps with $s$ tending to zero.

\lead{Proof.} Suppose otherwise. Always fix the step $\ell$ before passing to subsequences in $i$. We can arrange convergence of every bounded scalar quantity used below, including distances, weights and pairings. On each side we may assume that the points are either all old or all new. For new points we can make the cell index constant or tending to infinity. When both sides are new, fix by extraction whether the cells agree and, when they do, whether the samples agree and then whether the correction indices agree. For any case occurring at infinitely many steps, restrict to those steps. Denote the weights by $\lambda_i,\mu_i$, taking one for an old point. Write $\lambda,\mu$ for their limits.

\subsubsection{Old points, different cells and different samples}

Remove the weights from the new points on either side and replace them by the old samples used to construct them. This gives $Z_i\in A,\ F_i\in B$ with
\[
p(u_i/\lambda_i-Z_i)+p^*(v_i/\mu_i-F_i)=O(t).
\]
Pass to weak limits $Z_i\rightharpoonup X_0,\ F_i\rightharpoonup Y_0$, and denote the old discrepancy by $D_0$. Boundedness and weak lower semicontinuity give
\[
D_0\ge 3\delta/(\lambda\mu)-O(t)>2\delta.
\]
Hence $\langle X_0,Y_0,D_0\rangle\in\mathcal P_0$ and
\[
Y_0(TX_0)+aD_0=\lim_i F_i(TZ_i)
                       \ge (1-C_1\varepsilon)/(\lambda\mu)-O(t).
\]
Apply \eqref{eq:9} and use $\|T\|_G\le e^{2\varepsilon}$ to get
\begin{equation}
L(X_0)L_*(Y_0)\le\lambda\mu+O(t+\varepsilon).
\label{eq:12}\end{equation}
If the points on one side are new with constant cell index, only finitely many old samples occur there. A constant subsequence would imply $D_0=0$, a contradiction.

For a new vector let $x_i$ be the vector coordinate of its fine centre. Since the cell index tends to infinity, the old tails are weakly null. Pass to $x_i\rightharpoonup\widetilde x$ with $p(\widetilde x-X_0)\le h$. Apply \eqref{eq:1} at this weak limit. Replacing $p(\widetilde x)^4$ by $p(X_0)^4$ costs at most $4M^3h$, and replacing $p(x_i-\widetilde x)^4$ by $p(x_i-X_0)^4$ costs at most $32M^3h$. Thus
\begin{equation}
L(X_0)-\lambda\ \ge\
                c_1s\lim_i p(x_i-X_0)^4-O(sh),\qquad c_1>0.
\label{eq:13}\end{equation}
For an old vector the left-hand side is at least $s$. The analogous estimate holds on the dual side. Expand the difference of products as
\[
\big(L(X_0)-\lambda\big)L_*(Y_0)+\lambda\big(L_*(Y_0)-\mu\big).
\]
Since $t,\varepsilon,sh=o(s)$, \eqref{eq:12} rules out an old point on either side. Both sides are now new. Writing $f_i$ for the functional coordinate of the fine centre used on the functional side gives
\begin{equation}
\lim_i p(x_i-X_0)+\lim_i p^*(f_i-Y_0)
         =O\big((t/s+\varepsilon/s+h)^{1/4}\big)=o_{s\to0}(1).
\label{eq:14}\end{equation}
If the two cells are distinct, the old tails pair to a quantity tending to zero by the choice made in the later cell. Write $Z_i,F_i$ as the sums of their coarse centre coordinates and their old tails. By \eqref{eq:14} the upper limit of the sum of the distances from the coarse coordinates to $X_0,Y_0$ is at most $o_{s\to0}(1)+2h$. All tails are uniformly bounded. Thus
\[
D_0=\lim_i(F_i-Y_0)(Z_i-X_0)=o_{s\to0}(1).
\]
This contradicts $D_0>2\delta$. The estimate also accounts for the pairing of an earlier tail with a later centre, for which there was no selection condition. In the same cell with different old samples $j$, the cross pairing of the tails is at most $\varepsilon$ in absolute value and the conclusion is the same.

\subsubsection{The same sample with different correction indices}

Let the two fine centres be $\langle x_i,f'_i,d_i\rangle$ and $\langle x'_i,f_i,d'_i\rangle$. They are in the same cell, use the same $j$, and have different correction indices. Replace $v_i$ by the matched partner $\widehat v_i\in S$ of $u_i$. The two fine centres are at distance at most $2h$, so their values of $b$ in \eqref{eq:6} differ by $O(h)$ and their functional weights by $O(sh)$. The added functionals annihilate the common old tail and the coarse centre. Different correction indices pair to zero, whereas matching indices contribute an additional $q_j$. It follows that
\[
\widehat v_i(u_i)-v_i(u_i)\ge
                \lambda_i L_*(f'_i) q_j-O(h+th)\ge t^2/3 .
\]
Indeed, apart from the pairing of the corrections, the two base functionals differ by $O(h)$, and each added functional contributes at most $O(th)$ on the vector before its correction. As the cell indices tend to infinity, both sequences of added functionals are weakly null. Since $Ku_i\to Ku$,
\[
\limsup_i|(\widehat v_i-v_i)(Ku_i)|=O(h).
\]
Consequently $\liminf_i\widehat v_i(Tu_i)\ge1-C_1\varepsilon+at^2/3-O(h)>e^{2\varepsilon}$. This contradicts \eqref{eq:8} and \eqref{eq:10}. Here $a>0$ is fixed, and we take the limit of the compact term within each fixed step.

\subsubsection{Matching indices}

The two points are now a matched pair. Let their fine centre be $\langle x_i,f_i,d_i\rangle$, where $x_i\rightharpoonup x,\ f_i\rightharpoonup f$. Both kinds of tails are weakly null, so the unweighted new points also converge weakly to $x,f$. By the exact identity in \eqref{eq:7},
\[
D_1=\lim_i(f_i(x_i)+d_i)-f(x)
                 =\frac{\lim_i v_i(u_i)-v(u)}{\lambda\mu}>2\delta .
\]
Since $\mathcal P$ is closed for the original topology on the three coordinates, $\langle x,f,D_1\rangle\in\mathcal P_0$. Compactness gives
\[
\lim_i v_i(Tu_i)=\lambda\mu\big(f(Tx)+aD_1\big).
\]
Comparing \eqref{eq:9} directly with \eqref{eq:11} now gives $L(x)L_*(f)\le\lambda\mu+O(\varepsilon)$. This time no error of order $t$ or $h$ occurs.

Put $A_1=\lim_i p(x_i-x),\ B_1=\lim_i p^*(f_i-f)$. By \eqref{eq:1}, \eqref{eq:4} and the expansion of the difference of products,
\[
c_2s(A_1^4+B_1^4)\le O(\varepsilon).
\]
On the other hand, expanding $(f_i-f)(x_i-x)$ gives $|D_1-\lim_i d_i|\le A_1B_1$. The cell indices tend to infinity, so the first-centre rule gives $h/2\le A_1+B_1+A_1B_1$. These inequalities contradict $\varepsilon=o(sh^4)$, proving the claim.

\subsection{Localization on both sides of a maximizing sequence}\label{sec:localization}

Suppose that some operator fails to attain its norm for $N$. Compact operators attain their norms on reflexive spaces, so multiplication by a suitable nonzero real scalar gives a counterexample of the form
\[
T=aI+K,\qquad K\text{ compact},\quad a>0,\quad\|T\|_N=1 .
\]
We must have $a<1$. Indeed, $a\le1$. If $a=1$, the Ces\`{a}ro averages $P_m=m^{-1}\sum_{j=0}^{m-1}T^j$ form a bounded sequence in $I+\mathcal K(X)$ and have a weak cluster point $P$ in the reflexive space $L(X)$. The affine space $I+\mathcal K(X)$ is norm closed and convex, hence weakly closed. Infinite dimensionality implies $P\ne0$. Since $(I-T)P_m=(I-T^m)/m\to0$, we have $TP=P$. Normalizing any nonzero value of $P$ gives a norming vector for $T$, a contradiction.

Choose $N(z_n)=N^*(h_n)=1$ with $h_n(Tz_n)\to1$. On a subsequence,
\begin{equation}
z_n\rightharpoonup x,\qquad h_n\rightharpoonup f,\qquad
 d_*=\lim_n h_n(z_n)-f(x)=\frac{1-f(Tx)}a>0 .
\label{eq:15}\end{equation}
Indeed $Kz_n\to Kx$, so $f(Kx)=1-a\lim_n h_n(z_n)\ge1-a>0$. In particular both $x$ and $f$ are nonzero. Since $T$ fails to attain its norm, $N(Tx)<1$. Also
\begin{equation}
Tx\ne\pm x,\qquad T^*f\ne\pm f.
\label{eq:16}\end{equation}
If the first inequality failed, $x/N(x)$ would be a norming vector. If the second failed, any unit vector at which $f$ attains its norm would be a norming vector for $T$.

Choose two pairs of concentric balls as in Subsection~\ref{sec:cover} with $x\in C,\ f\in H$. Require the inverse images of the larger closed balls to be disjoint from their negatives and to avoid $\pm Tx,\pm T^*f$, respectively. This is possible by \eqref{eq:16} and injectivity of the compact maps. Fix a rational $0<\delta<d_*/8$.

\lead{Lemma.} There are a rational $\eta>0$ and a constant $\gamma>0$ such that for $D$ sufficiently close to $N$ and $n$ sufficiently large,
\begin{equation}
\begin{aligned}
 u\in B_D,\quad h_n(Tu)>1-\gamma &\quad\Longrightarrow\quad u\in A,\\
 v\in B_{D^*},\quad v(Tz_n)>1-\gamma &\quad\Longrightarrow\quad v\in B .
 \end{aligned}
\label{eq:17}\end{equation}
Here $A,B$ are defined using the chosen neighbourhoods and $\eta$.

\lead{Proof.} Suppose $D_i\to N,\ n_i\to\infty$ and $u_i\in B_{D_i}$ with $h_{n_i}(Tu_i)\to1$. Both $u_i$ and $z_{n_i}$ have evaluations tending to one under $T^*h_{n_i}$. Thus \eqref{eq:3} gives $u_i\rightharpoonup x$, and eventually $u_i\in C$. If there were no uniform margin, we could also choose $g_i\in B_{D_i^*}\cap H^+$ with $|g_i(u_i)|\to1$. Fix the sign $\sigma$ on a subsequence and apply the dual version of \eqref{eq:3} to $\sigma g_i,T^*h_{n_i}$ using $u_i$. This gives $g_i\rightharpoonup\sigma T^*f$, contrary to the choice of the larger closed ball. For the second assertion first compare $v_i,h_{n_i}$ at $Tz_{n_i}$, then compare the candidate vector, with its sign adjusted, and $Tz_{n_i}$ at $v_i$. The same contradiction follows. If no uniform choice of parameters existed, taking the bound on the norm distance and $\eta,\gamma$ to zero and the starting index to infinity would produce one of these sequences. This proves the lemma.

Fix all the parameters and take the steps in \eqref{eq:10}. The positive new points in $R,S$ are uniformly within $O(s)$ of old samples in $C,H$, respectively. Decreasing $\gamma$ if necessary, for all sufficiently small steps and all sufficiently large $n$ we have
\begin{equation}
h_n(Tu)\le1-\gamma\quad(u\in-R),\qquad
        v(Tz_n)\le1-\gamma\quad(v\in-S).
\label{eq:18}\end{equation}
Otherwise \eqref{eq:3} would again force negative new points to converge weakly to $x$ or $f$, contrary to the separation of the larger closed balls from their negatives.

\subsection{Extracting a pair of generators from two convex combinations}\label{sec:sampling}

Fix a sufficiently small step. By \eqref{eq:8} approximate $e^{-\varepsilon}z_n,e^{-\varepsilon}h_n$ by finite probability combinations supported on $B_D\cup R\cup(-R)$ and $B_{D^*}\cup S\cup(-S)$, respectively, with errors at most $1/n$ in $N,N^*$. Retain only points in $A\cup R$ on the vector side and in $B\cup S$ on the functional side. All retained points belong to the respective $G$ balls. We need no such assumption on discarded points.

If the discarded mass on the vector side is $\alpha_n$, \eqref{eq:17} and \eqref{eq:18} give
\[
e^{-\varepsilon}h_n(Tz_n)-1/n
 \ \le\ (1-\alpha_n)e^\varepsilon+\alpha_n(1-\gamma).
\]
Thus $\limsup_n\alpha_n\le(e^\varepsilon-e^{-\varepsilon})/\gamma$. Testing with $Tz_n$ gives the same estimate on the functional side. All original generators are uniformly bounded in $N,N^*$. Renormalize each retained combination to a probability and let $a_n,b_n$ be the respective means. Then
\begin{equation}
N(a_n-z_n)+N^*(b_n-h_n)\le C_0\varepsilon+o_n(1).
\label{eq:19}\end{equation}
Indeed, eventually all generators lie in the balls of radius two for $N,N^*$. Deleting mass $\alpha_n$ and renormalizing moves a mean by at most $4\alpha_n$. Thus $C_0=2+24/\gamma$ suffices. Here and below the constants are independent of the step. We first fix the step and then let $n\to\infty$, without requiring a uniform choice of tails.

Sample $U,V$ independently from the two retained combinations and denote the law of $(U,V,V(U))$ by $\nu_n$. Take as base space the product of the two weakly compact balls of radius two for $N,N^*$ and the interval $[-4,4]$. By separability and reflexivity this space is compact and metrizable. Along a subsequence the laws converge weakly to a probability $\nu$. Denote the coordinates by $(u,v,r)$. Testing with products of continuous functions shows that the first two coordinates remain independent under $\nu$. Their means $\bar u,\bar v$ are the respective weak limits of $a_n,b_n$. The integrals can be taken in the Bochner sense since the weak and norm Borel sets coincide in each separable space. Consequently
\begin{equation}
\begin{aligned}
 \int(r-v(u))\,d\nu
 &=\lim_n b_n(a_n)-\bar v(\bar u)\\
 &=d_*+O(\varepsilon).
 \end{aligned}
\label{eq:20}\end{equation}
The first equality uses independence twice. The second follows from \eqref{eq:15}, \eqref{eq:19} and weak lower semicontinuity. In detail, $\limsup_n|b_n(a_n)-h_n(z_n)|\le2C_0\varepsilon$ and $N(\bar u-x)+N^*(\bar v-f)\le C_0\varepsilon$. Thus the error in \eqref{eq:20} is at most $4C_0\varepsilon$. Only the continuous third coordinate is passed to the limit in law. The pairing itself need not be jointly weakly continuous.

Define $W(u,v,r)=ar+v(Ku)$. This is continuous on the base space by compactness of $K$. Hence
\begin{equation}
W\le e^{2\varepsilon}\text{ on }\operatorname{supp}\nu,
 \qquad
 \int W\,d\nu=\lim_n b_n(Ta_n)\ge1-C_2\varepsilon .
\label{eq:21}\end{equation}
The first assertion uses membership of all retained points in their respective $G$ balls. The second follows from \eqref{eq:19} and $\|T\|_N=1$ with $C_2=2C_0$. Since $|r-v(u)|\le 8$ and $8\delta<d_*$, once the error in \eqref{eq:20} is at most $\delta$, the set $\{r-v(u)\ge 3\delta\}$ has mass at least $\delta/2$. By \eqref{eq:21} the nonnegative function $e^{2\varepsilon}-W$ on the support has integral at most $(C_2+3)\varepsilon$. Taking $C_1>2(C_2+3)/\delta$, we obtain a point $(u,v,r)$ in that set and in the support with $W(u,v,r)\ge1-C_1\varepsilon$.

No atomicity assumption is needed. A probability measure on a compact metric space gives full measure to its support. Since all $\nu_n$ are concentrated on the closure of the retained triples, that closure contains the support of $\nu$. Hence there are $u_i\in A\cup R,\ v_i\in B\cup S$ converging weakly to $u,v$ with $v_i(u_i)\to r$. Thus
\[
\lim_i v_i(Tu_i)=W(u,v,r)\ge1-C_1\varepsilon,\qquad
 \lim_i v_i(u_i)-v(u)\ge3\delta .
\]
We obtained the probability limit and the sequence of generators within each fixed step $\ell$. Letting $\ell\to\infty$ gives precisely \eqref{eq:11}, which Subsection~\ref{sec:pairs} excludes. This proves Proposition~A.

The norm $N$ was fixed before $T$ was given. The neighbourhoods and rational parameters chosen after the hypothetical counterexample was specified all occur in the countable intersection of Subsection~\ref{sec:correction}. Thus the conclusion holds for all bounded operators simultaneously, without any norm precompactness assumption on the compact perturbations.

\section{Scalar coefficients and the recursive norm}\label{part:norm}

\subsection{Scalar coefficients for the auxiliary space}\label{sec:coefficients}

We turn to Proposition~B. We use the scalar estimates and finite selection lemma of Wang and Zhu \cite[Sections~2 and 3]{WZ}. Their ingredients are Schlumprecht's recursive norm \cite{S} and the method of Odell and Schlumprecht for selecting almost orthogonal coefficients \cite{OS}. Odell and Schlumprecht \cite[p. 263]{OS} credit Maurey with the entropy argument and Tomczak-Jaegermann with the idea of using square roots of coordinatewise products. We include the estimates with parameters because the length in the selection lemma must be independent of the sizes of the supports of the probability vectors.

Let $\Gamma$ be a countable set ordered as the natural numbers. All finitely supported arrays are real. Write $Q_J$ for restriction to an interval $J$ of $\Gamma$, and $J_1<\cdots<J_m$ for strictly successive intervals. Put $\phi(t)=\log_2(1+t)$. On finite arrays start with $\|\cdot\|_\infty$ and at each step take the supremum of the old norm and all the quantities
\[
\frac1{\phi(m)}\sum_{j=1}^m\|Q_{J_j}u\|_{\rm old}
             \qquad(m\ge2,\ J_1<\cdots<J_m)
\]
Denote the increasing limit by $\|\cdot\|_S$. It is bounded by $\|\cdot\|_1$, is unchanged on taking absolute values, and has contractive coordinate projections. Passing to the limit gives the same recursion with $\|u\|_\infty$ as the first term. In particular the sum of $m$ successive members of the dual unit ball has dual norm at most $\phi(m)$. All vectors and functionals in this subsection may be taken to be finitely supported.

For $0<\delta<1$, call a positive unit vector $u$ an $(n,\delta)$-average if it is the sum of $n$ successive nonzero nonnegative vectors of norms at most $(1+\delta)/n$. For a sequence of length $P$ require the $(n_i,\delta)$-averages $u_i$ to be successive and to satisfy
\[
n_1\ge 10\delta^{-2}\big(2^{36(P/\delta)^2}-1\big),\qquad
 \delta\sqrt{\phi(n_i)}\ge|\operatorname{supp}u_{i-1}|\quad(i\ge2).
\]
Then $n_{i+1}>|\operatorname{supp}u_i|\ge n_i$ and $\phi(n_i)\ge36P^2$. Every subsequence satisfies the conditions for its shorter length. Put $U=\sum_{i=1}^P u_i$. We claim that
\begin{equation}
\sum_{j\le m}\|Q_{J_j}U\|_S\le 2\phi(m)+4P,\qquad
                     \|U\|_S\le32P/\phi(P).
\label{eq:22}\end{equation}
For the first inequality, each term with $n_i>m$ contributes at most four, since at most $n_i+m-1$ pairs of intervals have a nonempty intersection. If $t$ is the last index with $n_t\le m$, the $t$th term contributes at most $\phi(m)$. The earlier terms contribute at most $P\sqrt{\phi(m)}\le\phi(m)$ in all, since every coordinate is at most one.

For the second bound we use the same intersection count at the nodes of a tree. On nonnegative vectors it suffices to take finite trees with leaves equal to coordinate evaluations or zero. An internal node sums $m\ge2$ child functionals and divides by $\phi(m)$. Nonzero children have successive supports. Zero children still count towards $m$. The norm at stage $k$ equals the supremum of the values of trees of height at most $k$. The leaves have height zero. Inductively, approximate the suprema independently on the intervals, replace leaves outside the respective intervals by zero, and join the resulting trees. Conversely, take the interval hulls of the supports of the nonzero children. Deleting zero children can only decrease the denominator. With one nonzero child use its value, and with none use zero.

We induct on the tree $f$, proving $\phi(N)f(x_I)\le32N$ simultaneously for every subset $I\subseteq\{1,\ldots,P\}$, where $N=|I|$ and $x_I=\sum_{i\in I}u_i$. The empty set is immediate. A leaf contributes at most one, and $\phi(N)\le N$ for nonnegative integers. At a node with $m$ children let $I_j$ consist of the indices in $I$ for which the support of the corresponding average meets that of child $f_j$. Write $t_j=|I_j|$ and $A_j=f_j(x_{I_j})$. Apply the first estimate to the selected subsequence and the support intervals of the nonzero children to get $\sum A_j\le2\phi(m)+4N$. With fewer than two nonzero children use the bound $N$ directly. If $N\le m^7$, then $\phi(N)\le7\phi(m)$, so $\phi(N)\sum A_j/\phi(m)\le2\phi(N)+28N\le30N$.

Otherwise put $r=N^{1/7}\ge m\ge2$. Order the intersecting pairs by the position of the intersection. Both indices are nondecreasing and at each step at least one increases. Thus $\sum t_j\le N+m$. By induction $A_j\phi(t_j)\le32t_j$, and we also have $A_j\le t_j$. For $t_j<r^5$ use $\phi(N)\le5r$ to get $A_j\phi(N)\le5r^6$. Indeed, $\ln(1+N)\le\ln 2+7\ln r$, $\ln r\le r/\mathrm e$, $\mathrm e>5/2$ and $\ln 2\ge2/3$. For the last bound integrate the tangent to $1/x$ at $3/2$ from one to two. For $t_j\ge r^5$ we have $1+N\le r^2(1+t_j)$ and hence $5\phi(N)\le7\phi(t_j)$. Thus
\[
\phi(N)\sum_{j=1}^m A_j\le 5mr^6+\frac{224}{5}(N+m)
           \le\frac{101}{2}N\le32N\phi(m).
\]
The last two inequalities use $64m\le m^7\le N$ and $2^{19}\le3^{12}$. Dividing by $\phi(m)$ completes the induction. Take $N=P$ to obtain \eqref{eq:22}.

Choose strictly increasing integers $P_h$ with
\[
P_h^{-1/4}\le2^{-h-6},\qquad P_h/\phi(P_h)\ge512\cdot4^h,\qquad
 \phi(P_{h+1})\ge P_h,\qquad h\ge1 .
\]
Put $\delta_h=2^{-h}$. Let $\mathcal C_h$ consist of the arrays
\[
c=\left(\frac{\sum_{i=1}^{P_h}u_i\odot v_i}{\sum_i v_i(u_i)}\right)^{1/2}
\]
where the product and square root are coordinatewise. Here the $u_i$ are averages with the preceding parameters, and the $v_i$ are nonnegative members of the dual unit ball supported on the supports of the corresponding $u_i$, with $v_i(u_i)\ge3/4$. Then
\begin{equation}
\|c\|_2=1,\quad \|c\|_\infty\le 2/\sqrt{P_h},\quad
 \langle c,c'\rangle\le2^{-\min(h,h')}
             \quad(c'\in\mathcal C_{h'},\ h'\ne h).
\label{eq:23}\end{equation}
Indeed, write $P=P_h<Q=P_{h'}$ and $V=\sum v_i$, using primes for the second family. By \eqref{eq:22}, $V'(U)\le6\phi(Q)$ and $V(U')\le32\phi(P)Q/\phi(Q)$. Pairing the factors crosswise and applying Cauchy--Schwarz bounds the square of the inner product by $(1024/3)\phi(P)/P$.

\lead{A selection length independent of the supports.} Given $m\ge2,0<\delta<1,0<e<1/4$, there is an $L$ with the following property. Among any $L$ successive finitely supported probability vectors $\mu_i$ one can find a consecutive segment $I$ of length at least $m$, a nonnegative $(m,\delta)$-average $u$ and a nonnegative member $v$ of the dual unit ball, both supported on the union of the supports in this segment, with $\operatorname{supp}v\subseteq\operatorname{supp}u$ and
\begin{equation}
\left\|u\odot v-|I|^{-1}\sum_{i\in I}\mu_i\right\|_1<e.
\label{eq:24}\end{equation}
Here $\log$ is the natural logarithm, with $\log 0=-\infty$, and we omit terms of weight zero. For a nonnegative finite vector $b$, let $H(b)$ be the maximum of $\sum_{b_j>0} b_j\log f_j$ on the positive part of the dual unit ball. Finite-dimensional compactness and upper semicontinuity give a maximizer supported exactly on $\operatorname{supp}b$. When $b$ is a probability vector, take a right derivative along $(1-t)f+tg$ for any nonnegative member $g$ of the dual unit ball. We get $\sum_{b_j>0}b_jg_j/f_j\le1$. By unconditionality, $w=b/f$, extended by zero off the support, satisfies $\|w\|_S=f(w)=1$.

Choose $\tau>0$ so small that $4\sqrt{m\tau}<e$ and $(1-2\sqrt{m\tau})^{-1}\le1+\delta$. Let $L=m^k$, with $k$ so large that $\log\phi(L)<k\tau$. This is possible since $\log\phi(m^k)=O(\log k)$. The sum of the maximizers for the $\mu_i$, divided by $\phi(L)$, is a test for their sum. Hence
\[
0\le \sum H(\mu_i)-H(\sum\mu_i)\le L\log\phi(L)< kL\tau .
\]
Partition the $L$ terms into a regular $m$-ary tree of intervals. At each internal node write $b_j$ for the averages on the children and $s$ for the length of each child. By homogeneity of $H$, the difference on the left is the sum over all internal nodes of $s(\sum H(b_j)-H(\sum b_j))$. Each summand is nonnegative, and the sum of $ms$ over a level is $L$. There is a node at which the expression in parentheses is at most $m\tau$.

Take a maximizer $v$ for $\sum b_j$. Write $b_j=w_j\odot f_j$ as above and put $q_j=w_j\odot v$. Then $\|q_j\|_1\le1$. By maximality,
\[
\sum_{\nu:b_j(\nu)>0} b_j(\nu)\log\frac{b_j(\nu)}{q_j(\nu)}
          =H(b_j)-\langle b_j,\log v\rangle\ge0
\]
and the sum of these quantities is at most $m\tau$. Using $-\log t\ge 2(1-\sqrt t)$ gives $\|\sqrt{b_j}-\sqrt{q_j}\|_2\le\sqrt{m\tau}$ and hence $\|b_j-q_j\|_1\le 2\sqrt{m\tau}$. Thus $a=\|\sum w_j\|_S$ lies between $m(1-2\sqrt{m\tau})$ and $m$. Put $u=\sum w_j/a$. Replacing $\sum q_j/m$ by $\sum q_j/a$ costs at most $1-a/m$ because $\sum\|q_j\|_1\le a$. The total error is at most $4\sqrt{m\tau}$, proving \eqref{eq:24}.

\subsection{A recursive norm on arbitrary finite-dimensional blocks}\label{sec:recursion}

We use the prefix coding idea of Gowers and Maurey \cite{GM} and the groups and labels of \cite[Definitions 4.1 to 4.4]{WZ}. Compared with the single chain in \cite[(4.4)]{WZ}, our formula \eqref{eq:25} tests different chains on successive intervals simultaneously. This permits the concatenation of nearly norming tests on several intervals, giving the lower estimate in \eqref{eq:27}. Put
\[
\mathcal D_0=\{2^{8j}:j\ge6\},\qquad a_d=d^{-1/8}.
\]
Order $\Gamma$ by alternating $c_i$ and $\gamma_d$, each family in increasing order. Let the array $a$ be zero at $c_i$ and equal to $a_d$ at $\gamma_d$. Thus $\|a\|_1=1/32,\ \|a\|_2^2=1/3072$.

Let $(F_i)$ be any sequence of nonzero finite-dimensional real spaces. Work first on their algebraic direct sum. Let $P_I$ denote restriction to an interval of whole blocks. Supports of vectors and functionals consist of the indices of their nonzero blocks. Choose a basis in each block solely to define rational coordinates. For the ordinary coordinate $c_i$ let $\mathcal B_{c_i}$ consist of all rational-coordinate points in the unit ball of $F_i^*$, acting only on block $i$. It contains zero and is dense in that ball. To a label $h$ assign the coefficient set
\[
A_h=\{\alpha\in c_{00}(\Gamma,\mathbb Q):\|\alpha\|_2\le1,\
             |\alpha|\le2c\text{ for some }c\in\mathcal C_h\}.
\]
By \eqref{eq:23}, $\|\alpha\|_\infty\le2^{-h}$, and for distinct labels the inner product of the absolute values is at most $4\cdot2^{-\min(h,h')}$.

A group $G$ records a label $h$, coefficients $\alpha\in A_h$, and one rational finitely supported functional $b_\gamma$ for each nonzero coefficient. Require $g_G=\sum \alpha(\gamma)b_\gamma\ne0$. Order groups by the \textkeypoint{actual block support} of $g_G$. Thus $G<G'$ means $\max\operatorname{supp}g_G<\min\operatorname{supp}g_{G'}$. The components in a group may overlap, and there is no further ordering requirement on the component supports of different groups. The possible group data form a countable set. Choose pairwise disjoint infinite label sets $H_d\subset[d,\infty)\cap\mathbb N$, leaving an infinite complement. Injectively code the pairs consisting of $d$ and a nonempty finite string of groups into that complement. Require the code $\sigma(d,G_1,\ldots,G_t)$ to exceed $d$, all the preceding labels and every block index in the preceding group supports. A recursive enumeration suffices. A chain of length $d$ consists of $d$ successive groups with first label in $H_d$ and each subsequent label equal to the code of the preceding string with $d$. Labels increase strictly along the chain. Each label appearing in a chain determines the length, its position and every preceding group.

Start with $\mathcal F_d(0)=\{0\}$. At stage $n$ let $\mathcal B_{\gamma_d}(n)$ be the rational absolutely convex hull of $\mathcal F_d(n)$. The ordinary coordinate sets stay fixed. A group is available at this stage if all its $b_\gamma$ belong to the corresponding $\mathcal B_\gamma(n)$. Take any successive finite intervals of whole blocks $I_1<\cdots<I_m$. For each $I_l$ choose \textkeypoint{independently} an available $d$-chain $(G_{lj})_{j=1}^d$. To obtain the next stage adjoin to $\mathcal F_d(n)$ all functionals
\[
a_d\sum_l t_l\sum_{j=1}^d b_{lj}g_{G_{lj}}P_{I_l},
       \qquad \|(t_l)\|_{4/3}\le1,\quad \|(b_{lj})_{j=1}^d\|_4\le1
\]
The coefficients are rational, as is $a_d$. Denote the unions over the stages by $\mathcal F_d,\mathcal B_\gamma$. Finitely many available groups always have a common stage. By density of rational points in finite-dimensional balls,
\begin{equation}
\begin{aligned}
 \rho_d(z)&=\sup_{f\in\mathcal F_d}|f(z)|
     =a_d\sup\left(\sum_l\left(\sum_j |g_{G_{lj}}(P_{I_l}z)|^{4/3}\right)^3\right)^{1/4},\\
 \Psi(z)_{c_i}&=\|z(i)\|_{F_i},\quad \Psi(z)_{\gamma_d}=\rho_d(z),\qquad
                         E(z)=\|\Psi(z)\|_2.
 \end{aligned}
\label{eq:25}\end{equation}
An empty family of tests gives zero. An outer interval restriction simply intersects the intervals $I_l$ with the restricting interval, leaving the group codes unchanged. Each stage is closed under such restrictions, with empty intersections deleted. Thus the interval projections are contractive for $E$.

Let $C_n$ be the supremum of the stage-$n$ norms of single-block vectors of norm one in their original blocks. Then $C_0=1,\ C_{n+1}^2\le1+C_n^2/3072$. Indeed, at most one group in one outer interval meets the block, and Cauchy--Schwarz controls its contribution. Thus $C_n^2\le3072/3071$. Monotone passage to the limit and the triangle inequality give
\[
\left(\sum_i\|z(i)\|_{F_i}^2\right)^{1/2}
      \le E(z)\le \sqrt{3072/3071}\sum_i\|z(i)\|_{F_i}.
\]
Denote the completion by $\mathcal E$. For an available group and any interval,
\begin{equation}
\|\Psi(z)-\Psi(y)\|_2\le E(z-y),\qquad
 |g_G(P_I z)|\le\langle|\alpha_G|,\Psi(z)\rangle\le E(z).
\label{eq:26}\end{equation}
For successive finite block vectors $z_i$ we have
\begin{equation}
\Big(\sum_i E(z_i)^4\Big)^{1/4}
    \le E\Big(\sum_i z_i\Big)
    \le C\Big(\sum_i E(z_i)^{4/3}\Big)^{3/4},
  \qquad C\le(1-2^{3/4}\|a\|_2)^{-1}.
\label{eq:27}\end{equation}
For the lower bound, concatenate tests on successive intervals for each $\rho_d$ and use the fact that the $\ell_2(\ell_4)$ norm dominates the $\ell_4(\ell_2)$ norm with the summations interchanged. For separated intervals insert the intervening gaps as additional blocks and then discard their contributions. Thus $\sum_l E(P_{I_l}z)^4\le E(z)^4$. More precisely, let $Q_A$ denote the coordinate restriction to $A\subseteq\Gamma$. Concatenating coordinate by coordinate and interchanging the summations as above gives
\[
\left(\sum_l\|Q_A\Psi(P_{I_l}z)\|_2^4\right)^{1/4}\le\|Q_A\Psi(z)\|_2 .
\]
All interchanges of mixed norms below are instances of Minkowski's inequality.

For the upper bound restrict first to at most $m$ terms. The best constant $C_m$ is finite by the triangle inequality. In a test in \eqref{eq:25}, take for each group the interval hull of its actual support intersected with $I_l$. Ignore empty contributions and distinguish hulls meeting one block vector from those meeting several. Collect the first kind according to the index $i$ met. For each $i$ the same chains applied to $z_i$ form an admissible test. Dropping nonnegative $4/3$ powers only decreases the test. Comparing $\ell_4(\ell_{4/3})$ with $\ell_{4/3}(\ell_4)$ bounds the total contribution of this kind by $(\sum_i\rho_d(z_i)^{4/3})^{3/4}$.

The hulls of the second kind are successive. Each $z_i$ meets at most two of them, since each such hull has to cross the left or the right endpoint of the interval supporting $z_i$. By \eqref{eq:26} a single group evaluation is bounded by the norm of the vector restricted to its hull, hence by $C_m$ times the $\ell_{4/3}$ norm of the individual norms it meets. Using $\ell_4\le\ell_{4/3}$ bounds this part by $2^{3/4}a_d C_m(\sum_i E(z_i)^{4/3})^{3/4}$. Take the $\ell_2$ norm over ordinary coordinates and all $d$. Since $4/3<2$, this gives $C_m\le1+2^{3/4}\|a\|_2 C_m$, proving \eqref{eq:27}.

The lower bound implies bounded completeness of the decomposition. Otherwise successive interval differences could stay bounded away from zero while the partial sums stayed bounded. The upper bound implies shrinking, since a functional bounded below by a fixed positive number on successive unit blocks would contradict $m^{3/4}=o(m)$. Hence $\mathcal E$ is reflexive. Indeed, applying the second adjoints of the finite initial projections to a bidual element gives compatible, uniformly bounded initial vectors. Bounded completeness gives their limit in $\mathcal E$, and shrinking shows that this limit represents the bidual element.

\section{Selection of blocks and the scalar-plus-compact decomposition}\label{part:decomp}

\subsection{An upper bound for a fixed number of terms}\label{sec:upper}

This subsection corresponds to \cite[Lemmas 5.1 and 6.1 and Proposition~6.2]{WZ}. With several intervals the maximum coefficient in the estimate for a fixed coordinate is replaced by the $\ell_4$ norm of the coefficients. This requires a separate choice of an exceptional term on each interval.

Suppose that $z_i$ are successive finite block vectors and $\Psi(z_i)\to w$ in $\ell_2$. We first show that $w=0$. In this subsection and Subsection~\ref{sec:operators} an outer interval in which the actual support of no group meets the support of the tested vector contributes zero. We omit such intervals when discussing first groups. The ordinary coordinates tend to zero. We may omit zero vectors. Fix $d$. In each $I_l$ of a test in \eqref{eq:25}, the first group with a nonzero evaluation on $z_i$ contributes at most $E(P_{I_l}z_i)$ before weighting. Their $\ell_4$ norm is at most $E(z_i)$ by \eqref{eq:27}. The labels of later groups on the same chain exceed $m_i=\min\operatorname{supp}z_i$. Fix the first $M$ coordinates of $\Gamma$, including ordinary coordinates. By \eqref{eq:26} each later evaluation is bounded by
\[
2^{-m_i}\sqrt M E(P_{I_l}z_i)
                +\|Q_{>M}\Psi(P_{I_l}z_i)\|_2 .
\]
The $\ell_4$ norm over $l$ of the second term is at most $\|Q_{>M}\Psi(z_i)\|_2$ by the coordinatewise concatenation and interchange of norms in the proof of the lower estimate of \eqref{eq:27}. Thus the weighted contribution of the later groups is at most
\[
a_d d^{3/4}\left(2^{-m_i}\sqrt M E(z_i)+\|Q_{>M}\Psi(z_i)\|_2\right).
\]
Letting first $i$ and then $M$ tend to infinity gives $w(\gamma_d)\le a_d\|w\|_2$. Therefore $\|w\|_2\le\|a\|_2\|w\|_2$, proving the assertion.

For a bounded sequence of successive blocks, pass to a subsequence so that $\Psi(z_i)$ converges coordinatewise, hence weakly in $\ell_2$, to $w$. By making the error on a fixed initial segment small and then cutting off the tail of the selected term, we obtain successive finite auxiliary intervals $E_i$ with
\begin{equation}
\xi_i=Q_{E_i}\Psi(z_i),\qquad \|\Psi(z_i)-w-\xi_i\|_2\to0 .
\label{eq:28}\end{equation}
This can be done simultaneously for countably many sequences by treating the first $n$ sequences at step $n$.

\lead{Selection lemma.} Let $(z_i)$ be successive finite block vectors with $E(z_i)\le B$ satisfying \eqref{eq:28}. Fix a positive integer $k$ and $\epsilon>0$. There is an infinite subsequence on which every $z=\sum_i t_i z_i$ with at most $k$ nonzero real coefficients and $\|t\|_2\le1$ satisfies the coordinatewise estimate
\begin{equation}
\Psi(z)\le\sum_i |t_i|\xi_i+\|t\|_4 w+E(z)a+e,\qquad
                   e\ge0,\quad\|e\|_2\le\epsilon .
\label{eq:29}\end{equation}
In particular, for $B>0,\ \epsilon\le B/4$ we have $E(z)\le3B$, since the right side has $\ell_2$ norm at most $2B+E(z)/32+B/4$.

\lead{Proof.} If infinitely many terms are zero, select them. Otherwise delete the zero terms. First fix $d$ and $\tau>0$. For each $i$ collect all labels that can occur on a $d$-chain with some associated coefficient vector satisfying $\langle|\alpha|,\Psi(z_i)\rangle>\tau$. Their number is uniformly bounded. Choose $h_0$ with $4B^2 2^{-h_0}<\tau^2/2$. For $m$ distinct labels above this threshold, add the absolute values of their witnessing vectors and apply \eqref{eq:23} to get $m^2\tau^2<B^2 m+m^2\tau^2/2$. Adjoin all ancestor labels of each retained label, increasing the bound by at most a factor of $d$. Pass to a subsequence on which the resulting sets have pairwise intersection equal to a fixed finite root $R$. This follows by induction on the size bound. If a label occurs infinitely often, pass to those sets and remove it before applying induction. Otherwise choose pairwise disjoint sets. Pass to a tail so that all block supports start after $\max(R\cup\{0\})$.

In any test, assign an outer interval meeting just one $z_i$ entirely to that term. At most $k-1$ outer intervals meet two or more participating terms. In each such interval take as first group the first whose actual support meets a participating term there. Together these groups contribute at most $a_d E(z)$. Among subsequent groups on the same chain, the pairs with $|g_{G_{lj}}(P_{I_l}z_i)|>\tau$ involve at most one $i$. Otherwise the earlier of two labels giving large evaluations would belong to both corresponding label sets, yet would exceed every label in the root. This argument also covers two large evaluations by the same group, since each set contains the label itself.

In each interval meeting several terms keep the contribution of this exceptional $i$ to all later groups. Different intervals may have different exceptions. For any one $i$ its assigned intervals are successive. We may complete the test in \eqref{eq:25} and then drop nonnegative powers. More explicitly, assign the single-term intervals and those with an exceptional term to the corresponding $i$, and denote the pairwise disjoint sets of interval indices by $L_i$. If $J_l$ is the set of retained group positions in the outer interval, then
\[
a_d^4\sum_i |t_i|^4\sum_{l\in L_i}
 \left(\sum_{j\in J_l}|g_{G_{lj}}(P_{I_l}z_i)|^{4/3}\right)^3
 \le\sum_i |t_i|^4\rho_d(z_i)^4 .
\]
The remaining small terms contribute at most $\sqrt k\,\tau$ per group since $\sum |t_i|\le\sqrt k$. By the triangle inequality,
\begin{equation}
\rho_d(z)\le a_d E(z)+\Big(\sum_i |t_i|^4\rho_d(z_i)^4\Big)^{1/4}
                       +a_dd^{3/4} k^{3/4}\tau .
\label{eq:30}\end{equation}
For the first groups use \eqref{eq:26} on each $I_l$ and then \eqref{eq:27}. Single-term intervals cause no small-term error.

Since the number of terms is bounded by the fixed integer $k$, we need simultaneous control of only finitely many chain coordinates. Choose $0<\epsilon_0<\epsilon/(2k+1)$ and an initial segment $H\subset\Gamma$ with $\|Q_{H^c}w\|_2<\epsilon_0$. Discard finitely many terms so that $E_i\cap H=\varnothing$ and $\Delta_i=|\Psi(z_i)-w-\xi_i|$ satisfies $\|\Delta_i\|_2<\epsilon_0$. Apply \eqref{eq:30} successively to the chain coordinates in $H$, making the last term on these coordinates at most the corresponding entry of a nonnegative vector $\tau'$ with $\|\tau'\|_2<\epsilon_0$. The ordinary coordinates are controlled directly by disjointness of the block supports.

On $H$, the triangle inequality in $\ell_4$ bounds the fourth root in \eqref{eq:30} by $\|t\|_4w+\sum_i|t_i|\Delta_i$. On $H^c$, apply the triangle inequality for each seminorm and use $\sum_i|t_i|\le k$ to bound the contribution of $w$. Thus in \eqref{eq:29} we may take
\[
e=\sum_i |t_i|\Delta_i+kQ_{H^c}w+\tau',
\]
whose norm is less than $(2k+1)\epsilon_0$. The same subsequence works for all admissible coefficients.

\subsection{Separating two directions and selecting twice}\label{sec:selection}

We use the two selections of \cite[Sections~7 and 8]{WZ}. As Wang and Zhu explain, the separation argument goes back to Argyros and Haydon \cite[Section~7]{AH}. The first separates directions on finite auxiliary intervals and reduces the fixed-coordinate contribution. The second compares the remaining moving part with a nonnegative coefficient vector of a prescribed label.

Suppose $x_i,y_i$ are both supported on successive finite intervals of blocks $I_i$ and
\[
E(x_i)=1,\quad E(y_i)\le B,\quad
                       \operatorname{dist}_E(y_i,\mathbb R x_i)\ge\eta>0 .
\]
Take $B\ge1$. On the unit circle $s^2+t^2=1$, the norms $E(sx_i+ty_i)$ are bounded away from zero uniformly, since $\eta |t|\le E(sx_i+ty_i)$ and $|s|\le E(sx_i+ty_i)+B|t|$. To treat all directions at once, apply \eqref{eq:28} just to $x_i$ and $y_i$, with common auxiliary intervals $E_i$.

Indeed, suppose that along a subsequence there are unit directions $(s_i,t_i)$ for which $z_i=s_ix_i+t_iy_i$ satisfies $\|Q_{E_i}\Psi(z_i)\|_2\to0$. Then the tails of $\Psi(z_i)$ are uniformly small. Off $E_i$ we have $\Psi(z_i)\le\Psi(x_i)+\Psi(y_i)$ coordinatewise, and the restriction of the right-hand side to the complement of $E_i$ converges in $\ell_2$ by \eqref{eq:28}. On $E_i$ we use the supposition. Since each finite initial segment is bounded, a further subsequence of $\Psi(z_i)$ converges in $\ell_2$. By the opening paragraph of Subsection~\ref{sec:upper}, its limit must be zero, contradicting the lower bound on $E(z_i)$. Thus, after discarding finitely many terms, there is a $b>0$ such that for every $i,s,t$,
\[
\|Q_{E_i}\Psi(sx_i+ty_i)\|_2\ge4b\sqrt{s^2+t^2}.
\]
On the finite-dimensional space over $I_i$ start with the functional $sx_i+ty_i\mapsto 4bt$ on $\operatorname{span}\{x_i,y_i\}$. Apply Hahn--Banach with the dominating seminorm $z\mapsto\|Q_{E_i}\Psi(z)\|_2$ to obtain
\[
\varphi_i(x_i)=0,\quad\varphi_i(y_i)=4b,\qquad
  \varphi_i=\sum_{\gamma\in E_i}\alpha_i(\gamma) f_{i,\gamma},
  \quad \alpha_i\ge0,\quad\|\alpha_i\|_2\le1 .
\]
Here $f_{i,\gamma}$ lies in the closed absolutely convex hull of the restrictions of $\mathcal B_\gamma$ to $I_i$ and is extended by $P_{I_i}$. Indeed, all sums of this form constitute a compact symmetric convex set in finite dimensions. Convexity follows by combining nonnegative coefficients coordinatewise, and its support function is precisely the seminorm. Each $f_{i,\gamma}$ can be approximated in norm by members of $\mathcal B_\gamma$ supported in $I_i$. For $c_k$ this follows from rational density in the finite-dimensional dual ball, using zero outside the interval. For $\gamma_d$ it follows from closure of $\mathcal F_d$ under interval restrictions and the rational absolutely convex hull.

\lead{Selection for a prescribed label.} Given $h$ and $\zeta>0$, in any tail one can choose finitely supported nonnegative coefficients with $\sum a_i^2=1$ and an available group $G$ of label $h$ supported in the interval hull of the corresponding $I_i$. Writing $z=\sum a_i x_i,\ \widehat z=\sum a_i y_i$, we can arrange
\begin{equation}
\begin{aligned}
 E(z)&\le9,\qquad |g_G(z)|<\zeta,\qquad g_G(\widehat z)>2b,\\
 |g_{G'}(P_I z)|&\le 5\cdot 2^{-\min(h,h')} \quad (h'\ne h) .
 \end{aligned}
\label{eq:31}\end{equation}
The last estimate holds simultaneously for all available groups of different label and all intervals. The local coefficients $a_i$ here are distinct from the fixed array $a$ of \eqref{eq:25}.

\lead{Proof.} Put $q=P_h$. Choose $0<e<1/8$ so small that $8e+3q^{-1/4}<2^{-h},\ 2e<\zeta/2,\ 2Be<b$. Use \eqref{eq:28} for $x_i$, extend $\alpha_i$ by zero off its auxiliary interval, and put
\[
\mu_i=(\xi_i^2+\alpha_i^2)/(\|\xi_i\|_2^2+\|\alpha_i\|_2^2).
\]
The denominator belongs to $[16b^2,2]$, so these are successive probability vectors.

Choose infinitely many successive finite index sets $J_l$ recursively. Keep $P=q$ in Subsection~\ref{sec:coefficients} and choose $n_1$ to meet its first-term condition. At each step first choose $n_l$ so large that $n_l^{-1/4}<e$ and $\delta_h\sqrt{\phi(n_l)}$ exceeds the sizes of all preceding average supports. The length conditions then hold for any $q$ selected terms, even after skipping intermediate terms. Let $L$ be the length given by \eqref{eq:24} for $n_l,\delta_h,e^2$. \textkeypoint{Fix this length before extracting} by \eqref{eq:29} with $k=L,\epsilon=e,B=1$. Apply \eqref{eq:24} to the first $L$ retained probabilities to obtain $J_l$, with $k_l=|J_l|\ge n_l$, and $u_l,v_l$ such that $u_l\odot v_l$ is within $e^2$ of the mean of these probabilities over $J_l$ in $\ell_1$. With
\[
z_l=k_l^{-1/2}\sum_{J_l} x_i,\qquad
 \bar\xi_l=k_l^{-1/2}\sum_{J_l}\xi_i
\]
we have $E(z_l)\le3,\ \Psi(z_l)\le\bar\xi_l+4a+e_l$, where $\|e_l\|_2\le2e$ includes the reduced $w$ term with coefficient $k_l^{-1/4}$.

Apply \eqref{eq:28} again, now to $z_l$. Its coordinatewise limit $w'$ has $\|w'\|_2\le3$. On the new intervals $E'_l$ the array $\Psi(z_l)$ is at most $\bar\xi_l+\Delta_l$, where $\Delta_l=Q_{E'_l}(4a+e_l)$ has $\|\Delta_l\|_2\le3e$ on a tail. Apply \eqref{eq:29} to this sequence with $k=q,\epsilon=e,B=3$ and take $q$ surviving terms indexed by $J$. Put $z=q^{-1/2}\sum_{l\in J}z_l$, with $a_i=1/\sqrt{qk_l}$ for $i\in J_l,l\in J$, and zero otherwise. Writing $e'$ for the error in this application of \eqref{eq:29}, put
\[
\Delta_0=e'+q^{-1/4}w'+q^{-1/2}\sum_{l\in J}\Delta_l.
\]
The $\Delta_l$ have disjoint supports. Hence
\[
E(z)\le9,\qquad
       \Psi(z)\le\sum_i a_i\xi_i+12a+\Delta_0,\quad
                         \|\Delta_0\|_2\le 4e+3q^{-1/4}.
\]
Put $\nu=\sum_i a_i^2\mu_i,\ \omega=q^{-1}\sum_{l\in J}u_l\odot v_l$. Then $\|\omega-\nu\|_1<e^2$, $c=\sqrt{\omega/\|\omega\|_1}\in\mathcal C_h$ and $\|\sqrt\nu-c\|_2\le\sqrt2 e$. Also $(\sum a_i\xi_i)^2,(\sum a_i\alpha_i)^2\le2\nu$. Indeed $v_l(u_l)>1-e^2>3/4$, and any $q$ surviving terms satisfy the length conditions of Subsection~\ref{sec:coefficients}. Setting $\Delta'=\sqrt2(\sqrt\nu-c)_+$ gives
\[
\Psi(z)\le\sqrt2c+12a+\Delta_0+\Delta',\qquad
      \bar\alpha=\sum a_i\alpha_i\le\sqrt2c+\Delta',\quad\|\Delta'\|_2\le2e .
\]
The functional $\Phi=\sum a_i\varphi_i$ takes the values zero and $4b$ on $z,\widehat z$, respectively. Truncate its coefficient vector $\bar\alpha$ coordinatewise at $2c$. The deleted part $d'$ has norm at most $2e$. The loss on $\widehat z$ is at most $\sum_i a_i\|Q_{E_i}d'\|_2 E(y_i)\le2Be$ and on $z$ at most $2e$. Both vectors are now fixed. Disjointness of the $E_i$ gives $\|\bar\alpha\|_2^2=\sum a_i^2\|\alpha_i\|_2^2\le1$. Approximate the retained nonnegative coefficients from below by nonnegative rationals. The resulting coefficient vector still belongs to $A_h$. Approximate the component functionals as above to obtain an available group while preserving the strict inequalities in \eqref{eq:31}. For groups of different label, \eqref{eq:26} and \eqref{eq:23} give the bound
\[
2\sqrt2\,2^{-\min(h,h')}+12\|a\|_1 2^{-h'}+2^{-h}
                               \le5\cdot 2^{-\min(h,h')}.
\]
This proves \eqref{eq:31}.

\subsection{Operators from closed subspaces to the ambient space}\label{sec:operators}

We prove that for every infinite-dimensional closed subspace $Y\subseteq\mathcal E$ and every bounded operator $T:Y\to\mathcal E$ there is a real $\lambda$ such that $T-\lambda\iota_{Y,\mathcal E}$ is compact.

We use the chain comparison and the proof of uniqueness of the scalar in \cite[Sections~9 and 10]{WZ}. The output lower bound in \cite[Theorem~1.3]{WZ} has exponent $3/4$. The new aggregation exponents and weights give $5/8$, still strictly larger than the input exponent $1/2$.

First compare the two sequences of Subsection~\ref{sec:selection}. Fix $n\in\mathcal D_0$. Start with any label in $H_n$ and apply \eqref{eq:31} recursively to obtain $n$ successive pairs $z_j,\widehat z_j$ and groups $G_j$ whose labels follow the chain coding. Set $R_0=n$. At step $j$ require the hull $J_j$ of the original intervals used to start at or beyond $R_{j-1}$, and take $\zeta=1/n$. After this step choose $R_j>R_{j-1}$ so that $(\sum_{d>R_j}\rho_d(z_j)^2)^{1/2}<1/n$. Write
\[
z=\sum_{j=1}^n z_j,\qquad \widehat z=\sum_{j=1}^n\widehat z_j .
\]
Take a single outer interval covering all $J_j$ and test with the prescribed chain. Since each group acts only on its own interval,
\begin{equation}
E(\widehat z)\ge 2b n^{3/4-1/8}=2b n^{5/8}.
\label{eq:32}\end{equation}
We show that $E(z)=O(\sqrt n)$. For $R_{s-1}<d\le R_s$, split the indices $j$ into $j<s$, $j=s,s+1$ and $j\ge s+2$, intersecting each part with $[1,n]$. For $d\le n$ put everything in the last part and for $d>R_n$ put everything in the first part.

The $\ell_2$ norm over $d$ of the $\rho_d$ evaluations of the first sums is at most one by the choices of the $R_j$ and the triangle inequality. The middle part gives at most $\sqrt{162n}$ since its squared contribution is at most $2\sum_j\sum_d\rho_d(z_j)^2\le162n$.

The last part is an interval restriction of $z$. Its prescribed labels satisfy $h_j\ge\max(d,n)$ since $h_j>\max\operatorname{supp}g_{G_{j-1}}\ge R_{j-2}$ for $j\ge2$. In any test in \eqref{eq:25}, outer intervals meeting only one vector of the last part contribute, after taking the $\ell_2$ norm over $d$, at most $(\sum_j E(z_j)^2)^{1/2}\le9\sqrt n$. Indeed, collect the intervals according to $j$ in $\ell_4$ and then bound this norm by the $\ell_2$ norm.

At most $n$ outer intervals meet several terms. Their first groups meeting a term contribute at most $a_d E(z)$ by \eqref{eq:27}. The first group has actual support at a nonzero coordinate of the tested block. All later labels exceed that position and hence are at least $\max(d,n)$. Expand every subsequent group evaluation as a sum over the terms of the last part. Separate the pairs according to whether the testing group and the prescribed term have the same label. By \eqref{eq:31}, pairs of different labels contribute at most
\[
5n d^{5/8}2^{-\max(n,d)} .
\]
per interval. Taking the $\ell_4$ norm costs at most another factor $n^{1/4}$. The square sum of these errors over $d$ is bounded independently of $n$, since $2^{-2\max(n,d)}\le2^{-n-d}$ and $\sum_{d\ge1}d^2 2^{-d}<\infty$.

Labels can agree only for $d=n$. In each outer interval the last match leaves just the evaluation of that testing group on the corresponding prescribed term, at most nine before weighting by \eqref{eq:26}. All earlier matching groups must themselves be identical because the last matching label determines its entire prefix. At most two $J_j$ are cut partially, each contributing at most nine. Earlier matches on fully included intervals contribute less than $1/n$ each by \eqref{eq:31}. Bounding the $\ell_{4/3}$ norm by the sum of absolute values gives at most $28a_n$ per interval and at most $28a_n n^{1/4}$ in total.

The sum of squares at ordinary coordinates is $\sum_j\sum_i\|z_j(i)\|_{F_i}^2\le81n$. Combining these bounds and using $\sum_{d\ge1}d^2 2^{-d}=6$ gives
\[
(1-1/\sqrt{3072}) E(z)
       \le (18+9\sqrt2)\sqrt n+1+5\sqrt6\,n^{5/4}2^{-n/2}+28n^{1/8}.
\]
Since $n^{3/4}2^{-n/2}\le1$ for $n\in\mathcal D_0$, we may take $C_3=75$ in
\begin{equation}
E(z)\le C_3\sqrt n .
\label{eq:33}\end{equation}
Both $C_3$ and the constant $b>0$ in \eqref{eq:32} are independent of $n$.

Let $u_i\in Y$ be a weakly null sequence of unit vectors. If $\operatorname{dist}_E(Tu_i,\mathbb R u_i)$ does not tend to zero, pass to a subsequence on which it is at least $2\eta>0$. Using weak nullity of both sequences and the finite-rank initial projections, alternately cut off initial segments and tails. This yields successive intervals $I_i$ such that the sum of the two truncation errors for $u_i,Tu_i$ is less than $\epsilon_i$, where $\sum\epsilon_i<1/2,\ (1+4B)\epsilon_i<\eta,\ B=1+\|T\|$. Normalize the first truncation to obtain $x_i$ and denote the second by $y_i$. Since $E(u_i-x_i)<2\epsilon_i$, the separation required in Subsection~\ref{sec:selection} follows by perturbation for $|t|\le2B$ and by the reverse triangle inequality otherwise. Each original index is selected at most once in the construction of \eqref{eq:32} and \eqref{eq:33}. Thus $z=\sum_i\theta_i x_i$ and $\widehat z=\sum_i\theta_i y_i$ with $0\le\theta_i\le1$. For $u=\sum_i\theta_i u_i$ we obtain
\[
E(u)\le C_3\sqrt n+1,\qquad E(Tu)\ge2bn^{5/8}-1 .
\]
This contradicts boundedness of $T$. We applied $T$ only to vectors in $Y$.

We have shown that $Tu_i-\lambda_i u_i\to0$, where we may take $|\lambda_i|\le2\|T\|$. Every infinite-dimensional $Y$ contains a weakly null unit sequence, obtained by successively annihilating the initial blocks and using shrinking. Take two such sequences and two subsequential limits $\lambda,\lambda'$ of their scalars. Extract alternately so that the interlaced terms are approximated by successive disjoint block intervals with errors tending to zero. The norms of the pairwise sums lie between $1-o(1)$ and two, so their normalizations form another weakly null unit sequence. Applying the preceding conclusion to these sums gives scalars $\lambda_i''$ with
\[
(\lambda-\lambda_i'')u_i+(\lambda'-\lambda_i'')u_i'\to0 .
\]
Restrict separately to the two intervals to obtain $\lambda=\lambda'$. Thus the scalar limit is independent of the sequence. Normalizing also shows that $T-\lambda\iota$ sends every bounded weakly null sequence to a norm-null sequence. As $Y$ is reflexive, every bounded sequence has a weakly convergent subsequence, so the difference is compact. Uniqueness follows from noncompactness of the inclusion. When $T(Y)\subset Y$, the difference is compact as a map into the closed subspace $Y$ as well.

\section{Construction of the real Banach space and proof of the theorem}\label{part:space}

\subsection{Fourth-power estimates on the space and its dual}\label{sec:fourth}

The upper bound in \eqref{eq:27} comes with a constant $C>1$. Carrying this constant into the dual estimate would lose a factor on the fixed term, whereas the first term in \eqref{eq:1} must have coefficient one. The decomposition in Subsection~\ref{sec:recursion} is shrinking, so the dual has the corresponding finite-dimensional decomposition. We apply the interval norm construction of Odell and Schlumprecht \cite[beginning of Section~2 and Proposition~2.12]{OSU} to this dual decomposition with exponents $4$ and $4/3$. We give the estimates we need. For $h\in\mathcal E^*$ put
\[
F^*(h)=\sup_{I_1<\cdots<I_m}
                         \left(\sum_j E^*(P_{I_j}^*h)^4\right)^{1/4}.
\]
The supremum runs over successive nonempty finite intervals of whole blocks. Inserting the intervening intervals can only increase the sum. In the algebraic direct sum let $S$ consist of all sums $\sum_i z_i$ of successive finite block vectors with $\sum_i E(z_i)^{4/3}\le1$. Single summands and \eqref{eq:27} show that the gauge $F$ of $\operatorname{co}S$ satisfies $E/C\le F\le E$. On extending it to the completion we have $B_F=\overline{\operatorname{co}}S$.

The displayed value $F^*(h)$ is exactly the supremum of $h$ on $S$. Indeed, contractivity of interval projections identifies $E^*(P_I^*h)$ with the norm of the restriction of $h$ to the interval subspace. Take a unit norming vector on each interval, then optimize over the nonnegative part of the $\ell_{4/3}$ unit ball. Thus $F^*$ is the dual norm of $F$, and $E^*\le F^*\le C E^*$. Intersecting the test intervals with any given interval shows that interval restrictions remain contractive for $F^*$.

For successive $J_i$, cut the nearly optimal tests for each $P_{J_i}^*h$ down to $J_i$ and concatenate them to get
\[
\Big(\sum_i F^*(P_{J_i}^*h)^4\Big)^{1/4}\le F^*(h).
\]
The lower bound in \eqref{eq:27} and H\"{o}lder's inequality give the original dual norm $E^*$ an upper $\ell_{4/3}$ estimate with constant one on successive blocks. Apply it to the restrictions on each interval and use $\ell_4(\ell_{4/3})\le\ell_{4/3}(\ell_4)$ with the order interchanged. This gives the same upper estimate with constant one for $F^*$. We do not need contractivity of projections onto arbitrary unions of separated intervals. For $z_i$ supported on $J_i$, the lower estimate for $F^*$ and H\"{o}lder's inequality give the right side below. For the left side take a norming functional for each nonzero $z_i$ and restrict it by $P_{J_i}^*$. Its dual norm stays equal to one. The upper estimate for $F^*$ puts every combination of these functionals with coefficients in the $\ell_{4/3}$ unit ball in the dual unit ball. Taking the supremum gives
\begin{equation}
\left(\sum_i F(z_i)^4\right)^{1/4}
        \le F\Big(\sum_i z_i\Big)\le
                      \left(\sum_i F(z_i)^{4/3}\right)^{3/4}
\label{eq:34}\end{equation}
for all successive block vectors. Hence for fixed $y$ and a bounded weakly null sequence $w_n$,
\begin{equation}
\begin{aligned}
 F(y)^4+F(w_n)^4 &\le F(y+w_n)^4+o(1),\\
 F(y+w_n)^{4/3} &\le F(y)^{4/3}+F(w_n)^{4/3}+o(1).
 \end{aligned}
\label{eq:35}\end{equation}
Indeed, approximate $y$ in norm by an initial segment. The corresponding initial projection is finite rank, so the initial segment of $w_n$ vanishes in norm as $n\to\infty$. Truncate the remaining tail and apply \eqref{eq:34}. Both bounds in \eqref{eq:35} pass to every closed subspace.

For any nonzero closed subspace $X\subset\mathcal E$ take $p=F|_X$. If $h_n\rightharpoonup0$ in $X^*$, then
\begin{equation}
p^*(f+h_n)^4\ge p^*(f)^4+p^*(h_n)^4+o(1).
\label{eq:36}\end{equation}
From any subsequence take a further one with $p^*(h_n)\to t$. For $t=0$ the assertion follows immediately. Otherwise take unit norming vectors $z_n\rightharpoonup z$ after extraction, and put $u_n=z_n-z$. The lower estimate in \eqref{eq:35} gives $\limsup p(u_n)\le1$, and $h_n(u_n)\to t$. For a unit norming vector $u_0$ of $f$ and any $a,b'\ge0,\ a^{4/3}+(b')^{4/3}=1$, the upper bound in \eqref{eq:35} gives $\limsup p(au_0+b'u_n)\le1$. Test with $f+h_n$ and take the supremum over $a,b'$ to obtain \eqref{eq:36}. For a zero functional use any unit vector. The lower bound in \eqref{eq:35} and \eqref{eq:36} give \eqref{eq:1} with $c=1$. The argument proves \eqref{eq:36} directly on the dual of the subspace and does not require the ambient projections to preserve the subspace.

\subsection{A subspace on consecutive blocks and Walsh tensor products}\label{sec:walsh}

We use Enflo's method of consecutive traces \cite[Lemmas 3--5]{E}. The row expansion \eqref{eq:39} below has the form of \cite[(2.4)]{CGJ}. See also \cite[Lemmas 2.6 and 2.7 and (2.19)]{GSS}. Summability of the differences calls for exact cancellation on the diagonal of the central block and small entries elsewhere. For cancellation, the squared row norms in the two column groups should be proportional to their column counts. For the other entries, we need small inner products between row groups at one level and between rows at consecutive levels. An orthogonal matrix of order five fixes the proportions. Tensor products of two Walsh matrices of order four control the inner products.

\lead{Two matrices of order four.} Let $W$ be the orthogonal matrix indexed by $\{0,1\}^2$ with entries $2^{-1}(-1)^{i\cdot j}$, and let $W'$ be obtained by negating column zero of $W$. Every row of $W$ has inner product of modulus $1/2$ with every row of $W'$, since $W(W')^*=I-\tfrac12\mathbf 1\mathbf 1^*$. Here and below a star denotes transpose and $\mathbf 1$ is a column of ones. This elementary four-dimensional observation is an instance of real mutually unbiased bases, cf. \cite[p. 5]{BST}. We choose the positions of the factors to use this estimate repeatedly in both types of inner products.

Number the levels from $n=0$ and put
\[
d_n=4^n,\qquad m_n=5d_n,\qquad N_n=4d_n=d_{n+1},\qquad
 \beta_n=2^{-\lfloor n/10\rfloor}.
\]
For $g=0,\dots,9$ put $U_{g,0}=(1)$ and define
\[
U_{g,n+1}=W_{g,n}\otimes U_{g,n},\qquad
 W_{g,n}=\begin{cases}W',&n\equiv g\pmod{10},\\ W,&n\not\equiv g\pmod{10}.\end{cases}
\]
Then $U_{g,n}$ is an orthogonal matrix of order $d_n$ with entries of modulus $2^{-n}$. For $g\ne g'$ every entry of $U_{g,n}U_{g',n}^*$ has modulus at most $\beta_n$. Indeed each row inner product is a product of row inner products of the factors. In every ten consecutive factors at least one position has column zero negated on exactly one side.

\lead{Estimates within and between levels.} Put $\tau=1/\sqrt5$. Let $V$ be the five-by-four matrix with $V_{0k}=\tau$ and $V_{rk}=\delta_{rk}-(1+\tau)/4$ for $1\le r,k\le4$. Its columns sum to zero individually. The inner product of columns $k,l$ is $\tau^2+\delta_{kl}-(1+\tau)/2+(1+\tau)^2/4=\delta_{kl}$. Thus $(\tau\mathbf1,V)$ is orthogonal.

Split the $m_n$ rows into five groups numbered $r=0,\dots,4$. For group $r$, put $g=r+5(n\bmod 2)$ and define the corresponding row blocks of $A_n,B_n$ to be
\[
\tau U_{g,n},\qquad
       (V_{r1}U_{g,n},\ldots,V_{r4}U_{g,n}).
\]
The matrix $(A_n,B_n)$ is the product of the block diagonal matrix with blocks $U_{g,n}$ and $(\tau\mathbf1,V)\otimes I_{d_n}$. It is therefore orthogonal. The matrices $A_n$ and $B_n$ have $d_n$ and $N_n$ columns, respectively. We have
\begin{equation}
\begin{aligned}
 (A_n A_n^*)_{ii}&=1/5,\qquad (B_n B_n^*)_{ii}=4/5,\\
 |(B_n B_n^*)_{ij}|&\le\beta_n\quad (i\ne j),\qquad
 |(B_n A_{n+1}^*)_{il}|\le\beta_n .
 \end{aligned}
\label{eq:37}\end{equation}
The diagonal identities follow from the row formulas. Distinct rows of $B_n$ in one group are orthogonal. For different groups the inner product is the product of the corresponding row inner product of $V$ and a row inner product of two differently indexed matrices $U$. This gives the third estimate. The indices on consecutive levels differ by construction, since the parity changes. Split a row of $U_{g',n+1}=W_{g',n}\otimes U_{g',n}$ into four parts. The mixed inner product is then the row inner product of $U_{g,n}$ and $U_{g',n}$ times $\tau$ times the inner product of a row of $V$ and a row of $W_{g',n}$. Each of the latter two factors has modulus at most one. This proves the last estimate.

\lead{The closed subspace.} Renumber the blocks of Subsection~\ref{sec:recursion} from zero, take $F_n=\ell_\infty^{m_n}$ and equip the ambient space with the equivalent norm $F$ of Subsection~\ref{sec:fourth}. Each block injection and each block projection into the original block space has norm at most two. Indeed $E/C\le F\le E$ with $C<2$, and for $E$ the respective bounds are $\sqrt{3072/3071}$ and one. For a finitely supported array $z=(z_n)$ with $z_n\in\mathbb R^{N_n}$, set $z_{-1}=0\in\mathbb R^{d_0}$ and put
\[
W_nz=A_nz_{n-1}+B_nz_n,\qquad J_0z=(W_nz)_{n\ge0}\in\mathcal E .
\]
Here $W_n$ denotes observation of the entire level. Since $B_n^*W_nz=z_n$, the map $J_0$ is injective. Let $X$ be the closure of its range. Then $X$ is infinite dimensional, separable and reflexive. Subsection~\ref{sec:operators} gives $L(X)=\mathbb RI+\mathcal K(X)$, and Subsection~\ref{sec:fourth} gives \eqref{eq:1}.

Identify vectors with their images under $J_0$. Write $e_{nk}$ for the image of the $k$th coordinate vector in group $n$, $f_{nj}(z)=(W_nz)_j$ and $e_{nk}^*(z)=(B_n^*W_nz)_k$. These functionals extend to $X$, and
\begin{equation}
\|f_{nj}\|\le2,\qquad
      \|e_{nk}\|\le4\cdot2^{-n},\qquad
      \|e_{nk}^*\|\le10\cdot2^n .
\label{eq:38}\end{equation}
Indeed the entries of $B_n$ and $A_{n+1}$ have modulus at most $2^{-n}$ and $2^{-n-1}$, respectively. Each column vector occupies only these two levels, and the norm of $e_{nk}^*$ is at most $2m_n2^{-n}$.

\lead{Consecutive traces.} In $L(X)^*$ put
\[
D_n=N_n^{-1}\sum_{k=1}^{N_n}[e_{nk},e_{nk}^*] .
\]
For coordinate $j$ at level $n+1$, let $e_j$ denote the corresponding standard column. Let $w_{n+1,j}$ have components $-A_{n+1}^*e_j/N_n$ and $B_{n+1}^*e_j/N_{n+1}$ in groups $n,n+1$, with all other components zero. Then
\begin{equation}
D_{n+1}-D_n=\sum_{j=1}^{m_{n+1}}[w_{n+1,j},f_{n+1,j}] .
\label{eq:39}\end{equation}
Expand $f_{n+1,j}$ using the formula for $W_{n+1}$. The mixed coefficients are the entries of $A_{n+1}^*B_{n+1}$ and its transpose, both zero. Orthogonality within the two column groups gives the two traces.

The vector $w_{n+1,j}$ occupies only observation blocks $n,n+1,n+2$. Its central block is
\[
\left(\frac{B_{n+1}B_{n+1}^*}{N_{n+1}}-
               \frac{A_{n+1}A_{n+1}^*}{N_n}\right)e_j.
\]
The $j$th entry vanishes since $N_{n+1}=4N_n$. By \eqref{eq:37} and $A_{n+1}A_{n+1}^*+B_{n+1}B_{n+1}^*=I$, the other entries have modulus at most $2\beta_{n+1}/N_n$. In the preceding and following blocks the respective bounds are $\beta_n/N_n$ and $\beta_{n+1}/N_{n+1}$. Hence
\[
\|w_{n+1,j}\|\le\frac{8\beta_n}{N_n}=\frac{40\beta_n}{m_{n+1}},
 \qquad
 \sum_j\|w_{n+1,j}\|\|f_{n+1,j}\|\le80\beta_n .
\]
Since $\sum_{n\ge0}\beta_n=20$, we may sum \eqref{eq:39} absolutely. Thus $u=\lim_nD_n$ exists and $u(I)=1$ by $e_{nk}^*(e_{nk})=1$.

Finally we use weakly null sequences to annihilate compact operators. This is a direct case of the criterion attributed to Figiel in \cite[Appendix]{JS}, cf. \cite[Proposition~3.5]{GSS}. For any choice of $k(n)$ the sequence $2^ne_{n,k(n)}$ is bounded and weakly null. Indeed the ambient decomposition is shrinking, every fixed initial projection is eventually zero on the sequence, and functionals on the subspace extend by Hahn--Banach. For a compact operator $K$, \eqref{eq:38} gives
\[
|D_n(K)|\le 10\max_{1\le k\le N_n}\|K(2^n e_{nk})\|\longrightarrow0 .
\]
Choose a maximizing index at each level to see the convergence. Thus $u(K)=0$ and $u(T)=\chi(T)$ for all $T\in L(X)$.

\subsection{Reflexivity of the operator space and the conclusion}\label{sec:conclusion}

Continue with the norm $F|_X$. On every operator-norm bounded set, $u$ is continuous for the weak operator topology. Indeed each $D_n$ is a finite linear combination of point evaluations, and $D_n\to u$ uniformly on that set. No uniform estimate on unbounded weak operator convergent nets is needed.

Since $X$ is reflexive, $B_{L(X)}$ is compact for the weak operator topology. Place the values of an operator in a product of weakly compact balls. Linearity and the norm bound persist in the limit. By the scalar-plus-compact property,
\[
B_{\mathcal K(X)}=\{T\in B_{L(X)}:u(T)=0\}
\]
is compact in that topology. Since $X$ is separable and reflexive, $X^*$ is also separable. Countable norm-dense sets on the two sides metrize the weak operator topology on bounded sets.

Here is the compactness principle of Kalton \cite[Corollary 1]{K} in this setting. Put $\mathcal D=(B_X,\mathrm{weak})\times(B_{X^*},\mathrm{weak})$. Embed $\mathcal K(X)$ isometrically into $C(\mathcal D)$ by $K\mapsto h_K$, where $h_K(x,f)=f(Kx)$. Compactness of $K$ takes bounded weakly convergent sequences to norm convergent ones, and $\mathcal D$ is compact and metrizable, so $h_K$ is continuous. By Hahn--Banach and the Riesz representation theorem, each bounded linear functional on $\mathcal K(X)$ is represented by a finite signed measure on $\mathcal D$. If a sequence $K_i$ in the compact operator ball converges to $K$ in the weak operator topology, then $h_{K_i}$ are uniformly bounded and converge pointwise to $h_K$. Dominated convergence gives weak convergence to $K$ in $\mathcal K(X)$. Sequential continuity is continuity on the metrizable ball, so every such functional is weak operator continuous there. The ball is therefore weakly compact and $\mathcal K(X)$ is reflexive. Since it has codimension one in $L(X)$, the latter is reflexive.

Equivalent norms preserve reflexivity, compactness and the scalar-plus-compact decomposition. Thus $X$ with the norm $p=F|_X$ from Subsection~\ref{sec:fourth} satisfies all the hypotheses of Proposition~A. This proves Proposition~B. Choose one norm $N$ supplied by Proposition~A on this same $X$. Equivalence with $p$ preserves completeness and infinite dimensionality. Every nonzero bounded operator attains its norm at a unit vector. The zero operator does so at any unit vector. This proves Theorem~1.

\lead{Adjoints.} Reflexivity gives norm attainment for every functional. For $T\ne0$, take a unit vector $x$ as above and a unit functional $f$ satisfying $f(Tx)=N(Tx)$. Then $\|f\circ T\|=\|T\|$.

\lead{The compact approximation property.} The construction in Subsection~\ref{sec:walsh} also shows that $X$ fails the compact approximation property. Set aside the finite sum $D_0$. Take $\lambda_n=n$ for $n\ge1$. Since $\sum_{n\ge1}n\beta_{n-1}<\infty$, the estimate following \eqref{eq:39} gives $\sum_{n\ge1,j}\lambda_n\|w_{nj}\|\|f_{nj}\|<\infty$. Write each nonzero $w_{nj}$ as $\|w_{nj}\|\lambda_n$ times $w_{nj}/(\lambda_n\|w_{nj}\|)$. The latter vectors together with zero form a compact set. Thus $u$ is continuous for the topology of uniform convergence on compact sets. Since $u(I)=1,\ u(K)=0$, even compact operators cannot approximate $I$ in this topology.

\lead{A direct use of finite traces.} In Proposition~A one may replace reflexivity of $L(X)$ by the assumption that $\chi$ is a norm limit of finite linear combinations of point evaluations. Under the remaining hypotheses the two conditions are equivalent. If the operator space is reflexive, the evaluations separate operators, so their span is norm dense in the dual by Hahn--Banach. The first part of this subsection proves the converse. We now use finite traces directly to prove \eqref{eq:2} and the endpoint in Subsection~\ref{sec:localization}. Let $D_n$ be such an approximating sequence. Fix $\Lambda\in L(X)^{**}$. For fixed $z$ the map $g\mapsto\Lambda([z,g])$ belongs to $X^{**}$. Reflexivity of $X$ gives a representative $Pz\in X$. Uniqueness gives linearity and $\|Pz\|\le\|\Lambda\|\|z\|$. Hence $\Lambda([z,g])=g(Pz)$ for every point evaluation. Each $D_n$ is a finite linear combination of these, so dual norm convergence gives $\Lambda(\chi)=\chi(P)$. Applying an arbitrary $\Lambda$ to both sides of \eqref{eq:2} therefore amounts to testing at $P$, and the result follows from $P=\chi(P)I+K_P$.

The convergence $D_n\to\chi$ in dual norm persists under equivalent renormings. For $a=1$ in Subsection~\ref{sec:localization} all the averages satisfy $\chi(P_m)=1$. If $T$ has no nonzero fixed point, then for each $z$ every weakly convergent subsequence of $P_m z$ has limit zero since $(I-T)P_m\to0$. Thus $P_m$ tends to zero in the weak operator topology. Fixing $n$ and letting $m\to\infty$ gives $D_n(P_m)\to0$. Since $\|P_m\|_N\le1$, we obtain $1\le\|\chi-D_n\|_{L(X,N)^*}$ for every $n$, contrary to $D_n\to\chi$.

\subsection{Comparison with the construction of Lin, Lei and Sheng}\label{sec:lls}

In Subsection~\ref{sec:operators} we proved the scalar-plus-compact decomposition for maps from closed subspaces into the ambient space. This allowed us to choose the maps $W_n$ in Subsection~\ref{sec:walsh} solely to control the traces. Lin, Lei and Sheng \cite{LLS} incorporate the trace estimates into the definition of the norm itself. We describe the real case, writing $Y$ for their space before the final renorming.

\lead{The norming set.} In their \href{https://github.com/CoolRmal/norm-attainment/tree/122e752f5f9d3d52495fab5dcb7da88981f6e0cf/NormAttainment/Construction}{construction}, $Y$ is the completion of $c_{00}$ in the norm $\|x\|_Y=\sup_{v\in V}|v(x)|$. The initial functionals include the coordinates and the two-level Walsh functionals $v_{ti}$ below. At each step they add weighted sums of signed entries selected from admissible records and combinations of earlier functionals grouped according to their assigned intervals. The interval data allow them to decompose sequences of functionals and prove reflexivity. For $T\in L(Y)$ they show that $e_j^*(Te_j)$ converges to a scalar $\lambda$. Estimates on functionals whose intervals move out to infinity then show that $T-\lambda I$ sends weakly null sequences to norm null sequences. Reflexivity gives compactness.

\lead{Consecutive traces.} For $t\ge t_0$ put $M=4^t$. The consecutive coordinate sets $J_t,J_{t+1}$ have sizes $M,4M$. In \href{https://github.com/CoolRmal/norm-attainment/blob/122e752f5f9d3d52495fab5dcb7da88981f6e0cf/NormAttainment/Construction/Walsh.lean}{\texttt{Walsh.lean}}, Lin, Lei and Sheng explain how the column selection in their formalization differs from the random permutation used in their draft. For a Walsh matrix of order $8M$, the Lean construction selects the $M$ columns indexed by the graph of a map $h:(\mathbb Z/2)^{2t}\to(\mathbb Z/2)^3$ and the $4M$ columns indexed by $(x,h(x)+(1,d))$ with $d\in(\mathbb Z/2)^2$. A counting argument gives a choice of $h$ and column signs controlling correlations between rows, including those on the shared level of consecutive matrices. Scaling the two groups of columns by $M^{-1/2}$ and $(4M)^{-1/2}$ gives matrices $P,Q$ with rows $p_i,q_i$ on the respective coordinate sets. Column orthogonality gives
\[
 P^\top P=8I_M,\qquad Q^\top Q=2I_{4M},\qquad P^\top Q=0.
\]
Write $p_i^*,q_i^*$ for the coordinate functionals with the same coefficients as the rows. By the estimates in \cite{LLS}, the following vectors and functionals belong to $B_Y$ and $B_{Y^*}$, respectively.
\[
 u_{ti}=M^{1/16}(p_i+q_i),\qquad v_{ti}=M^{1/16}(p_i^*-q_i^*).
\]
Set $Z_t=M^{-1}\sum_{j\in J_t}[e_j,e_j^*]$, where $[x,f](T)=f(Tx)$. Expanding the sum below, the mixed terms vanish by $P^\top Q=0$. The diagonal coefficients after division by $8M$ are $1/M$ and $-1/(4M)$ before the common factor $M^{1/8}$. This gives the identity of \href{https://github.com/CoolRmal/norm-attainment/blob/122e752f5f9d3d52495fab5dcb7da88981f6e0cf/NormAttainment/Construction/Tensor.lean}{\texttt{Tensor.lean}} and its estimate
\[
 \frac1{8M}\sum_{i=1}^{8M}[u_{ti},v_{ti}]=M^{1/8}(Z_t-Z_{t+1}),
 \qquad \|Z_t-Z_{t+1}\|\le 2^{-t/4}.
\]
Thus $Z_t$ converges in $L(Y)^*$ to a functional $Z$ with $Z(I)=1$. The coordinate functionals have norm one and tend pointwise to zero by density of $c_{00}$. They therefore tend uniformly to zero on $\overline{K(B_Y)}$ for compact $K$. Since $\|e_j\|_Y=1$, this gives $Z(K)=0$ and hence $Z(T)=\lambda$. In \eqref{eq:39} we obtained the same cancellation by alternating two families of five tensor product bases built from Walsh matrices of order four. Our bound for the sum of the products of the row norms is $80\beta_n$, where $\beta_n=2^{-\lfloor n/10\rfloor}$.

\lead{A consequence for compact approximation.} Applying the argument of Subsection~\ref{sec:conclusion} to their identity shows that $Y$ also fails the compact approximation property. Indeed, take
\[
 C=\{0\}\cup\{e_j:j\in J_{t_0}\}
 \cup\bigcup_{t\ge t_0}\{u_{ti}/(t+1):1\le i\le 8\cdot4^t\}.
\]
Each level is finite and its scaled vectors have norm at most $1/(t+1)$, so $C$ is compact. Summing the differences starting at $Z_{t_0}$ gives
\[
 |Z(T)|\le \Big(1+\sum_{t\ge t_0}(t+1)2^{-t/4}\Big)\sup_{x\in C}\|Tx\|_Y .
\]
For $T=I-K$ with $K$ compact the left side equals one. Hence no compact operators approximate $I$ uniformly on $C$.

\lead{Renorming.} The same trace also enters the perturbation argument. Suppose $z_i\rightharpoonup x$, $g_i\rightharpoonup f$ and $g_i(z_i)\to f(x)+d$. Evaluating at $\lambda I+K$ gives the limit $f((\lambda I+K)x)+d\lambda$ since $Kz_i\to Kx$ in norm. By reflexivity of $L(Y)$ this gives \eqref{eq:2} with $Z$ in place of $\chi$. In both proofs Mazur's lemma turns this weak limit into finite convex averages. Both then use two scales of localization to adjust the unit ball and its polar while controlling the pairings between different groups. See the \href{https://github.com/CoolRmal/norm-attainment/blob/122e752f5f9d3d52495fab5dcb7da88981f6e0cf/blueprint/Perturb.md}{proof notes of Lin, Lei and Sheng}, Sections~2 and 6--11.

Lin, Lei and Sheng use equivalent uniformly Kadec--Klee norms on $Y$ and $Y^*$ for weak and weak-star convergence, respectively. In Proposition~A the quantitative drop comes from \eqref{eq:1}. Indeed, if $P(y_i)\le1$, $y_i\rightharpoonup y$ and $\liminf_i P(y_i-y)\ge\sigma>0$, then $P(y)^4\le1-c\sigma^4$. On the dual, weak and weak-star convergence agree by reflexivity. The authors' note in \href{https://github.com/CoolRmal/norm-attainment/blob/122e752f5f9d3d52495fab5dcb7da88981f6e0cf/NormAttainment/Renorming/Main.lean}{\texttt{Renorming/Main.lean}} reports a residual set of norms in their draft (Theorem~3.1). The Lean theorem there supplies one such norm, which suffices for the existence question.

\section*{Formal verification}
\noindent The Lean theorem \texttt{MO232291.Tables.real\_example} proves Theorem~1 over $\mathbb R$. The declaration \texttt{OMA.S\_mo\_232291.main} uses this real case to answer the original question \cite{O3}. The file \texttt{MO232291.lean} was compiled locally with Lean 4.33.1 and Mathlib (commit \texttt{0df444a360ea}). The program \texttt{leanchecker} replayed the declarations in the Lean kernel. The axiom report for the final theorem lists only propositional extensionality, the axiom of choice and the soundness of quotient types. The formalization gives an alternative argument for the successive-block estimates in Subsection~\ref{sec:fourth}. These checks do not cover the comparison in Subsection~\ref{sec:lls} or the consequence for compact approximation on $Y$ derived there.

\section*{Use of artificial intelligence}
\noindent The author selected the problem, suggested approaches, supplied references and guided the research. OpenAI Codex explored alternatives, developed the construction and proofs, drafted the paper, and wrote and tested the Lean formalization. For this revision Codex compared the two constructions using the source files and proof notes in \cite{LLS} and drafted Subsection~\ref{sec:lls}.


\clearpage
\begin{thebibliography}{99}
\bibitem{AH}
S. A. Argyros and R. G. Haydon, \href{https://doi.org/10.1007/s11511-011-0058-y}{\emph{A hereditarily indecomposable $\mathcal L_\infty$-space that solves the scalar-plus-compact problem}}, Acta Math. 206 (2011), 1--54.

\bibitem{B}
J. M. Baker, \href{https://doi.org/10.1090/S0002-9939-1982-0656104-0}{\emph{Reflexivity of operator spaces}}, Proc. Amer. Math. Soc. 85 (1982), 366--368.

\bibitem{BST}
P. O. Boykin, M. Sitharam, M. Tarifi and P. Wocjan, \href{https://arxiv.org/abs/quant-ph/0502024v2}{\emph{Real mutually unbiased bases}}, arXiv:quant-ph/0502024v2 (2005).

\bibitem{CGJ}
P. G. Casazza, C. L. Garc\'{i}a and W. B. Johnson, \href{https://doi.org/10.1090/S0002-9939-01-06142-1}{\emph{An example of an asymptotically Hilbertian space which fails the approximation property}}, Proc. Amer. Math. Soc. 129 (2001), 3017--3023.

\bibitem{DJM}
S. Dantas, M. Jung and M. Mart\'{i}n, \href{https://arxiv.org/abs/2609.00794}{\emph{On operators whose adjoints or second adjoints attain their norms}}, arXiv:2609.00794 (2026).

\bibitem{DJC}
S. Dantas, M. Jung and G. Mart\'{i}nez-Cervantes, \href{https://doi.org/10.1017/S1474748021000311}{\emph{On the existence of non-norm-attaining operators}}, J. Inst. Math. Jussieu 22 (2023), 1023--1035.

\bibitem{D}
A. M. Davie, \href{https://doi.org/10.1112/blms/5.3.261}{\emph{The approximation problem for Banach spaces}}, Bull. London Math. Soc. 5 (1973), 261--266.

\bibitem{E}
P. Enflo, \href{https://doi.org/10.1007/BF02392270}{\emph{A counterexample to the approximation problem in Banach spaces}}, Acta Math. 130 (1973), 309--317.

\bibitem{FP}
T. Figiel and A. Pe{\l}czy\'{n}ski, \href{https://doi.org/10.1070/RM1974v029n06ABEH001304}{\emph{On Enflo's method of constructing Banach spaces without the approximation property}}, Russian Math. Surveys 29 (1974), no. 6, 157--170.

\bibitem{GM}
W. T. Gowers and B. Maurey, \href{https://arxiv.org/abs/math/9205204}{\emph{The unconditional basic sequence problem}}, J. Amer. Math. Soc. 6 (1993), 851--874.

\bibitem{GMZ}
A. J. Guirao, V. Montesinos and V. Zizler, \href{https://doi.org/10.1007/978-3-319-33572-8}{\emph{Open Problems in the Geometry and Analysis of Banach Spaces}}, Springer, Cham, 2016, Problem~217.

\bibitem{GSS}
J. Guo, L. Sun and Y. Sun, \href{https://arxiv.org/abs/2612.20015v1}{\emph{Slow Hilbertian distortion, finite-dimensional decompositions, and hereditary approximation}}, arXiv:2612.20015v1 (2026).

\bibitem{H}
J. R. Holub, \href{https://www.jstor.org/stable/2037920}{\emph{Reflexivity of $L(E,F)$}}, Proc. Amer. Math. Soc. 39 (1973), 175--177.

\bibitem{J}
R. C. James, \href{https://doi.org/10.1007/BF02759950}{\emph{Weak compactness and reflexivity}}, Israel J. Math. 2 (1964), 101--119.

\bibitem{JS}
W. B. Johnson and A. Szankowski, \href{https://doi.org/10.4064/sm-58-1-91-97}{\emph{Complementably universal Banach spaces}}, Studia Math. 58 (1976), 91--97.

\bibitem{K}
N. J. Kalton, \href{https://kaltonmemorial.missouri.edu/assets/docs/ma1974a.pdf}{\emph{Spaces of compact operators}}, Math. Ann. 208 (1974), 267--278.

\bibitem{KOS}
V. A. Khatskevich, M. I. Ostrovskii and V. S. Shulman, \href{https://facpub.stjohns.edu/ostrovsm/EXT\_PROP.dvi}{\emph{Extremal problems for operators in Banach spaces arising in the study of linear operator pencils}}, Integral Equations Operator Theory 51 (2005), 109--119.

\bibitem{LLS}
Y. Lin, Y. Lei and J. Sheng, \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-15-000062&version=1}{\emph{A reflexive Banach space on which every bounded operator attains its norm}}, Palomar, \texttt{PALOMAR-2026-12-15-000062}, version~1, 15 December 2026. \href{https://github.com/CoolRmal/norm-attainment/tree/122e752f5f9d3d52495fab5dcb7da88981f6e0cf}{Lean source and proof notes, commit \texttt{122e752f5f9d}}.

\bibitem{OS}
E. Odell and Th. Schlumprecht, \href{https://doi.org/10.1007/BF02398436}{\emph{The distortion problem}}, Acta Math. 173 (1994), 259--281.

\bibitem{OSU}
E. Odell and Th. Schlumprecht, \href{https://arxiv.org/abs/math/0507509v2}{\emph{A universal reflexive space for the class of uniformly convex Banach spaces}}, Math. Ann. 335 (2006), 901--916, arXiv:math/0507509v2.

\bibitem{O1}
M. I. Ostrovskii, \href{https://dehesa.unex.es/server/api/core/bitstreams/5f071c3f-5bdb-454c-8263-cfbbe6c5b1a3/content\#page=15}{\emph{Section 12 in V. K. Maslyuchenko and A. M. Plichko, Some open problems on functional analysis and function theory}}, Extracta Math. 20 (2005), 51--70, esp. 65--66.

\bibitem{O2}
M. I. Ostrovskii, \href{https://facpub.stjohns.edu/ostrovsm/EX\_PR\_II.dvi}{\emph{Extremal problems for operators in Banach spaces arising in the study of linear operator pencils, II}}, Integral Equations Operator Theory 51 (2005), 553--564.

\bibitem{O3}
M. Ostrovskii, \href{https://mathoverflow.net/questions/232291}{\emph{Do there exist infinite-dimensional Banach spaces in which every bounded linear operator attains its norm?}}, MathOverflow, question 232291 (2016), with comments by Ostrovskii and Petrov (2016) and Ostrovskii (2018).

\bibitem{S}
Th. Schlumprecht, \href{https://doi.org/10.1007/BF02782845}{\emph{An arbitrarily distortable Banach space}}, Israel J. Math. 76 (1991), 81--95.

\bibitem{WZ}
P. Wang and Z. Zhu, \href{https://arxiv.org/abs/2612.20780v1}{\emph{Reflexive Banach space with scalar-plus-compact property}}, arXiv:2612.20780v1 (2026).

\end{thebibliography}
\end{document}